\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,hmargin=27mm,vmargin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,amsthm}
\usepackage{needspace,booktabs,array}
\usepackage{xcolor,tikz}
\definecolor{ink}{RGB}{25,68,92}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Upper and lower bounds for the universal asymptotic rank exponent},pdfauthor={Josh Alman, Mateusz Michalek, Virginia Vassilevska Williams}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\AR}{\widetilde{\mathrm R}}
\newcommand{\R}{\mathrm R}
\newcommand{\MM}{\mathrm{MM}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\betastar}{1.1949900035}
\newcommand{\betarational}{\frac{10161}{8503}}

\title[The universal asymptotic rank exponent]{Upper and lower bounds for the universal asymptotic rank exponent}
\author{Josh Alman}
\author{Mateusz Micha\l ek}
\author{Virginia Vassilevska Williams}
\date{26 November 2026}
\begin{document}


\begin{abstract}
Asymptotic rank is the exponential growth rate of ranks of tensor powers.
Over a field $k$, let $\alpha_k$ be the least exponent $a$ such
that every tensor in $(k^n)^{\otimes3}$ has asymptotic rank at most
$n^a$, for every $n$. We prove
\[
 \frac2{\sqrt3}\le\alpha_k\le\betarational<1.195
\]
over every field. The lower bound is an exact calculation on an
equilateral triangle. For the upper bound, we minimize a logarithmic
tensor invariant over radial placements, then let two radii readjust
as the third changes. A resulting endpoint inequality is compared
with Euclidean lower bounds that retain the joint inner-product data.
An exact finite verification completes the proof.
\end{abstract}
\maketitle

\section{Introduction}

Fix a field $k$. The \emph{rank} $\R_k(T)$ of a three-tensor
$T\in U\otimes V\otimes W$, with finite-dimensional factors,
is the least number of decomposable tensors $u\otimes v\otimes w$
whose sum is $T$; put $\R_k(0)=0$. The product $S\boxtimes T$
groups corresponding factors of the ordinary tensor product.
Submultiplicativity of rank gives the limit
\begin{equation}\label{eq:asymptotic-rank-definition}
 \AR_k(T)=\lim_{m\to\infty}\R_k(T^{\boxtimes m})^{1/m}
          =\inf_{m\ge1}\R_k(T^{\boxtimes m})^{1/m},
\end{equation}
called the \emph{asymptotic rank}. It measures the exponential
growth of the ranks of tensor powers.

The \emph{universal exponent} is
\begin{equation}\label{eq:alpha-definition}
 \alpha_k=\sup_{n\ge2}\ \sup_{0\ne T\in(k^n)^{\otimes3}}
                       \log_n\AR_k(T).
\end{equation}
Thus $\alpha_k$ is the least $a$ such that $\AR_k(T)\le n^a$
in every $n\times n\times n$ tensor space, or \emph{cubic format}.
Unless otherwise specified, $\log$ denotes $\log_2$.

\begin{theorem}\label{thm:main}
For every field $k$,
\begin{equation}\label{eq:main-interval}
 \frac2{\sqrt3}\le\alpha_k\le\beta_*:=\betarational.
\end{equation}
More explicitly:
\begin{enumerate}
 \item For every integer $n\ge1$ and every
 $T\in(k^n)^{\otimes3}$, one has $\AR_k(T)\le n^{\beta_*}$.
 \item For every $\varepsilon>0$ and every sufficiently large
 integer $n$, there exists $T\in(k^n)^{\otimes3}$ such that
 $\AR_k(T)>n^{2/\sqrt3-\varepsilon}$.
\end{enumerate}
\end{theorem}

The endpoints are $1.154700538\ldots$ and
$\beta_*\approx\betastar$. Equivalently, the upper bound gives,
for each fixed $T\in(k^n)^{\otimes3}$ and every $\varepsilon>0$,
\[
 \R_k(T^{\boxtimes m})\le n^{(\beta_*+\varepsilon)m}
\]
for all sufficiently large $m$.

The elementary range is $1\le\alpha_k\le2$. Expansion in bases
of two factors gives rank at most $n^2$. If $e_1,\ldots,e_n$ is
the standard basis of $k^n$, the diagonal
$\Delta_3(n)=\sum_{j=1}^n e_j\otimes e_j\otimes e_j$ has
asymptotic rank $n$: grouping tensor indices as matrix rows and
columns, a \emph{flattening}, gives matrix rank $n^m$ on its
$m$th power.

\subsection*{The four main ideas}

\emph{1. An actual minimizing extension.}
Strassen's theorem expresses asymptotic rank as the maximum of
\emph{spectral points}: tensor invariants $\phi$ that are
multiplicative on grouped products and monotone under linear maps
on the factors. Their full definition is in Section~\ref{sec:spectrum}.
The identity tensor $E_{ab}(q)=\sum_{j=1}^q e_j\otimes e_j$
between positions $a,b$, with one-dimensional factors elsewhere, defines a distance
$d(a,b)=\log_2\phi(E_{ab}(2))$, after identifying positions at
distance zero. An exact extension adds an auxiliary position $p$
while preserving all old tensor values. Let $a_1,a_2,a_3$ be the
original positions. In the product of the identities $E_{pa_i}(n)$,
apply at $p$ the linear functional whose basis values are the
coefficients of $T$. This gives
\[
 \phi(T)\le n^{d(p,a_1)+d(p,a_2)+d(p,a_3)}.
\]
The exact-extension theorem supplies a position attaining the
smallest possible exponent.

\smallskip
\noindent\emph{2. A radial minimum and an optimized neighboring profile.}
Near that minimizing position, the three original factors determine
three rays. We place a binary diagonal---four indices sharing a
label with two possible values---at their origin and at one point
on each ray. Minimize its logarithmic value with the three radial
lengths summing to one. Polynomial multiplication proves
differentiability at this minimum and bounds the variation of its
derivatives. Allowing two radii to readjust as the third changes
gives a two-variable minimum, the \emph{neighboring profile}.
A reciprocal convexity inequality supplies an explicit upper bound
for its value at a chosen endpoint.

\smallskip
\noindent\emph{3. Compatible Euclidean comparisons.}
The geometric input identifies Euclidean diagonal values with
\emph{mean width}: the average length of projections, normalized
to equal length on a segment. Our lower bounds keep all pairwise
inner products, the \emph{Gram matrix}, together. A concavity
argument then reduces an angular minimum to four vertices of one
polygon. Estimates referring to a common comparison position are
imposed together at that position. The origin remains in every
configuration; it can increase mean width beyond half the perimeter
of the other three points.

\smallskip
\noindent\emph{4. An exact finite cover.}
The remaining real parameters are covered by \emph{boxes}, products
of closed intervals. Each box is excluded by an inequality valid
throughout it or subdivided further. Integer arithmetic verifies
all numerical enclosures and the complete cover~\cite{Swarm1245}.
The final step uses the proved bound $\alpha_k\le239/200$ to
bound the radial invariant from below; Section~\ref{sec:certificate}
records this dependency and the earlier certificates it requires.

\subsection*{Inputs and related work}

The extended asymptotic rank conjecture predicted
$\alpha_{\mathbb C}=1$~\cite[Problem~15.5]{BCS}; see also
\cite{Str94}. Our lower bound contradicts it, using OpenAI's
Euclidean spectral values~\cite{OAIgeometry} and an equilateral
triangle.

For infinite $k$, Kaski and Micha\l ek~\cite[Theorem~6]{KM}
constructed an explicit sequence of zero-one tensors whose
normalized asymptotic-rank exponents tend to $\alpha_k$.
Thus the worst exponent over all tensors is captured by one
explicit family.

For comparison, write $e_{ij}=e_i\otimes e_j$. The matrix
multiplication tensor is
\[
 \MM_q=\sum_{i,j,\ell=1}^q
          e_{ij}\otimes e_{j\ell}\otimes e_{\ell i},
\]
and its exponent $\omega_k$ is the infimum of $w$ for which
$\R_k(\MM_q)=O(q^w)$. Strassen's general bound is
$\alpha_k\le2\omega_k/3$; see~\cite[Lemma~25]{KM}.
Alman and Li~\cite[Theorem~5]{AL} improved the corresponding
bound $n^{2\omega_k/3}$ for every fixed $n\ge3$.
Their saving in the exponent tends to zero as $n$ grows;
they asked for an improvement uniform in $n$~\cite[Problem~41]{AL}.

Independently, Liu~\cite[Theorem~1.1]{Liu} proved, over every field,
\[
 \alpha_k\le\frac{\omega_k}{\sqrt3}\le\frac{3\sqrt3}{4}.
\]
The second inequality uses $\omega_k\le9/4$
\cite[Theorem~1.1]{ABZ}. We also use the quadratic constraint on
spectral points in~\cite[Proposition~4.14]{ABZ}.

Anthropic's midpoint inequality controls distances to an
intermediate factor position~\cite[Theorem~C.1]{Claude}.
OpenAI's exact extensions preserve all old tensor values, and its
Euclidean theorem identifies diagonal values with mean width
\cite{OAIgeometry}. Section~\ref{sec:geometry} states these inputs
and explains their meaning. Coefficient tensors of polynomial
multiplication provide radial regularity and curvature
\cite{OAImm,SwarmRadial}. The upper proof works first over an
algebraically closed field; invariance under algebraic extension
then gives every field.

\subsection*{A short history of the swarm bounds}
The swarm recorded an exponent below $1.38585$ on 22 November 2026,
$\omega_k/\sqrt3$ on 24 November, and $1.1969$ on 25 November
\cite{SwarmHistory,Swarm11969}. On 26 November, the completed bounds
$2391/2000=1.1955$ and $239/200=1.195$ preceded the present
$\betarational$~\cite{Swarm1218,Swarm11950,Swarm1245}.
Section~\ref{sec:certificate} lists the bounds needed as inputs.

\subsection*{AI assistance}
The ideas and this manuscript were developed with the assistance of Astra.

\section{Spectral points and identity tensors}\label{sec:spectrum}

A tensor on a finite label set $J$ is an element of
$\bigotimes_{i\in J}V_i$. A factor $V_i=k$ is a \emph{scalar factor}.

\begin{definition}
A tensor $T$ is a \emph{restriction} of $S$, written $T\le S$,
if linear maps on the individual factors take $S$ to $T$.
The \emph{direct sum} $S\oplus T$ places the arrays in separate
diagonal blocks, in $V_i\oplus W_i$ at every position $i$.
The product $S\boxtimes T$ groups corresponding factors.
\end{definition}

Local changes of basis and \emph{padding} by zero coordinates
preserve rank and asymptotic rank: both give restrictions in both
directions, using inclusion and coordinate projection for padding.

\begin{definition}
A \emph{spectral point} on $J$, where $|J|\ge2$, is a function
$\phi$ from tensors on $J$ to $\mathbb R_{\ge0}$ satisfying
\begin{align*}
 \phi(0)&=0, & \phi(1)&=1,\\
 \phi(S\oplus T)&=\phi(S)+\phi(T), &
 \phi(S\boxtimes T)&=\phi(S)\phi(T),
\end{align*}
and $\phi(T)\le\phi(S)$ whenever $T\le S$. Here $1$ is any
nonzero decomposable tensor, up to mutual restriction.
\end{definition}

Matrix rank after flattening across a fixed partition of $J$ into
two nonempty parts is an example. For three positions, Alman,
Li and Pratt~\cite[Theorem~1.1]{ALP} constructed explicit spectral
points beyond these flattening ranks over every field. The full diagonal
\[
 \Delta_J(q)=\sum_{a=1}^q\bigotimes_{i\in J}e_a
\]
is the direct sum of $q$ copies of $1$, so $\phi(\Delta_J(q))=q$.
For $T\ne0$, the restrictions $1\le T\le\Delta_J(\R_k(T))$,
applied also to powers, give
\[
 1\le\phi(T)\le\AR_k(T)\le\R_k(T).
\]
Strassen proved the converse after maximizing over spectral points.

\begin{theorem}[Strassen's spectral characterization {\cite{Str}}]
\label{thm:spectral}
For every tensor on a finite label set with at least two elements,
\[
 \AR_k(T)=\max_\phi\phi(T),
\]
where $\phi$ ranges over the spectral points on that set.
\end{theorem}

Thus an upper bound must hold for every spectral point; a lower
bound needs only one.

\subsection*{Identity tensors define distances}
For nonempty $S\subseteq J$, let $\Delta_S(q)$ share one
$q$-valued diagonal index among $S$, with scalar factors elsewhere.
For distinct positions $a,b$, write
\[
 E_{ab}(q)=\Delta_{\{a,b\}}(q)=\sum_{j=1}^q e_j\otimes e_j.
\]
Contraction with $E_{ab}(q)$ transfers a $q$-dimensional factor
between $a$ and $b$ without changing its coefficients. Put
\[
 H(T)=\log_2\phi(T),\qquad
 \delta(S)=H(\Delta_S(2)),\qquad d(a,b)=H(E_{ab}(2)),
\]
for $T\ne0$, and set $d(a,a)=0$. Multiplicativity makes $H$
additive on grouped products. A full binary diagonal has value
one; a singleton diagonal is a nonzero vector and has value zero.

\begin{lemma}\label{lem:price-calculus}
The function $d$ is a pseudometric: it is symmetric, nonnegative,
zero on the diagonal, and satisfies the triangle inequality.
For every $q\ge1$ and nonempty $S$,
\begin{equation}\label{eq:diagonal-price}
 H(\Delta_S(q))=\delta(S)\log_2q.
\end{equation}
Writing $\diam(S)=\max_{a,b\in S}d(a,b)$ for its diameter, for any tree whose
vertices lie in $J$ and include $S$,
\begin{equation}\label{eq:tree-bounds}
 \diam(S)\le\delta(S)\le
       \sum_{ab\text{ an edge of the tree}}d(a,b).
\end{equation}
\end{lemma}
\begin{proof}
Contraction at the common position gives
$E_{ac}(2)\le E_{ab}(2)\boxtimes E_{bc}(2)$, proving the
triangle inequality; symmetry and nonnegativity are immediate.
Tensoring diagonals multiplies dimensions, while projection reduces
them. Comparing powers of $q$ with consecutive powers of two and
passing to the limit proves~\eqref{eq:diagonal-price}.

A diagonal restricts to an identity tensor between any two of its
positions, giving the lower tree bound. For the upper bound, put
a binary identity on each edge. At every vertex, kill unequal
incident labels and identify equal ones. Retain this label at
vertices of $S$ and contract it elsewhere. The result is
$\Delta_S(2)$, so monotonicity and multiplicativity give the bound.
\end{proof}

Forgetting a diagonal factor shows that $\delta$ is monotone in
its set of positions. In particular, $0\le d(a,b)\le1$ for a
spectral point on three labels.

\subsection*{Placements and normalization}
A \emph{placement} $x=(x_1,\ldots,x_r)$ assigns factor $i$ of
$T\in\bigotimes_{i=1}^rV_i$ to position $x_i$. Factors at the
same position are grouped by tensor product; unoccupied positions
carry $k$. Its \emph{support} is $\{x_1,\ldots,x_r\}$.
Write $H(T;x)$ for the logarithmic value at this placement.
Moving each factor, of dimension $q_i=\dim V_i$, by an identity
tensor in either direction gives the \emph{transport estimate}
\begin{equation}\label{eq:transport}
 |H(T;x)-H(T;y)|\le\sum_i d(x_i,y_i)\log_2q_i.
\end{equation}
Thus positions at distance zero can be identified without changing
values. A nonzero tensor placed at one position is a vector and
has value zero.

For example, flattening across $a\mid\{b,c\}$ gives
$d(a,b)=d(a,c)=1$ and $d(b,c)=0$: the identity between $b$ and
$c$ lies on one side of the flattening and has matrix rank one.

For $S\subseteq J$, write $\oplus_S$ for direct sum on $S$ and
$\iota_*T$ for insertion of scalar factors outside $S$.
The tensors $\iota_*(U\oplus_S V)$ and
$\iota_*U\oplus_J\iota_*V$ differ: the latter also has a
two-dimensional direct-sum factor at each position outside $S$.
Consequently restriction to fewer positions requires normalization.

\begin{lemma}[Normalization on a subset of positions]
\label{lem:subset-normalization}
Let $\phi$ be a spectral point on $J$ and
$\varnothing\ne S\subseteq J$. Put
\[
 G(T)=\phi(\iota_*T),\qquad e=\log_2G(\Delta_S(2))=\delta(S).
\]
If $e>0$, then $\phi_S(T):=G(T)^{1/e}$ is a spectral point on
$S$, and
\begin{equation}\label{eq:subset-price-scale}
 H(\iota_*T)=e\log_2\phi_S(T)\qquad(T\ne0).
\end{equation}
If $e=0$, then $G(T)=1$ and $H(\iota_*T)=0$ for every
nonzero tensor on $S$.
\end{lemma}

For instance, $G(1\oplus_S1)=2^e$, whereas $G(1)+G(1)=2$.
The power $1/e$ restores additivity, as follows.

\begin{proof}
Scalar insertion preserves restrictions and products, so $G$ is
monotone and multiplicative, with $G(\Delta_S(q))=q^e$.
For $e>0$ and $U,V\ne0$, put
\[
 A=G(U)^{1/e},\qquad B=G(V)^{1/e},\qquad C=G(U\oplus_S V).
\]
Group the expansion of $(U\oplus_S V)^{\boxtimes m}$ according
to the number $j$ of copies of $U$. Up to local coordinates,
the $j$th group is
\[
 \Delta_S\!\left(\binom mj\right)
 \boxtimes U^{\boxtimes j}\boxtimes V^{\boxtimes(m-j)},
\]
with zeroth powers interpreted as $1$. Its value is
$\bigl(\binom mj A^jB^{m-j}\bigr)^e$. Each group restricts from
the full tensor, which in turn restricts from the direct sum of
these groups formed on $J$. Additivity of $\phi$ on $J$ gives,
with $M_m=\max_{0\le j\le m}\binom mj A^jB^{m-j}$,
\[
 M_m^e\le C^m\le(m+1)M_m^e.
\]
The binomial theorem gives
$(A+B)^m/(m+1)\le M_m\le(A+B)^m$. Taking $m$th roots and
letting $m\to\infty$ yields
$C=(A+B)^e$, proving additivity. Zero summands cause no difficulty;
the other spectral axioms follow from those of $G$.

If $e=0$, the restrictions $1\le T\le\Delta_S(\R_k(T))$ give
$1\le G(T)\le\R_k(T)^0=1$ for $T\ne0$.
\end{proof}

\begin{definition}\label{def:spectral-space}
A \emph{spectral space} over $k$ consists of a metric space
$(X,d)$ with logarithmic values $H(T;x)$ at finite placements.
Grouping factors at one position and inserting scalar factors do
not change values, and $H(E_{ab}(2))=d(a,b)$.
For every finite $S\subseteq X$ of positive diameter, the number
$\delta(S)=H(\Delta_S(2);S)$ is positive and there is a spectral
point $\phi_S$ such that
\[
 H(T;x)=\delta(S)\log_2\phi_S(T)\qquad(T\ne0)
\]
whenever $x$ is supported in $S$, with $T$ viewed as a tensor on
$S$ by grouping factors and inserting scalar factors. Nonzero
tensors at a single point have value zero. Set $H(0;x)=-\infty$;
all finite logarithmic estimates concern nonzero tensors.
\end{definition}

A spectral point gives such a space after identifying positions at
distance zero. The tree bounds~\eqref{eq:tree-bounds} hold in every
spectral space. On finite sets $S\subseteq J$ of positive diameter,
compatibility reads
\begin{equation}\label{eq:lower-normalization}
 \delta(J)\log_2\phi_J(\iota_*T)
 =\delta(S)\log_2\phi_S(T)\qquad(T\ne0).
\end{equation}
The scale factors give a common logarithmic value even though the
normalized spectral points may differ. Multiplying $d$ and $H$
by the same positive number rescales $\delta$ and leaves every
$\phi_S$ unchanged.

\subsection*{Passing to an algebraic closure}
The analytic upper proof uses algebraically closed fields. The
following descent argument gives the result over every field.

\begin{lemma}[Invariance under algebraic extension]\label{lem:field-transfer}
If $E/k$ is an algebraic field extension and $T$ is a three-tensor
defined over $k$, then $\AR_E(T)=\AR_k(T)$.
\end{lemma}
\begin{proof}
A rank decomposition over $k$ remains one over $E$, giving one
inequality. Conversely, fix $m\ge1$ and an $r$-term decomposition of
$T^{\boxtimes m}$ over $E$. Its coefficients lie in a finite
extension $K/k$, of degree $d$. Choose a $k$-linear map
$\lambda:K\to k$ with $\lambda(1)=1$ and a basis
$b_1,\ldots,b_d$ of $K$. The form $\lambda(xyz)$ is a sum
of $d^2$ products of linear forms, since
\[
 \lambda(xyz)=\sum_{i,j=1}^d x_i y_j\lambda(b_i b_jz),
 \qquad x=\sum_i x_i b_i,\quad y=\sum_j y_j b_j.
\]
Raise the decomposition to its $s$th power and apply $\lambda$
to its coefficients. The left side is unchanged; each of the
$r^s$ decomposable $K$-tensors becomes a sum of at most $d^2$
decomposable $k$-tensors. Hence
\[
 \R_k(T^{\boxtimes ms})\le d^2r^s.
\]
Letting $s\to\infty$ with $m,K$ fixed gives
$\AR_k(T)\le r^{1/m}$. Minimize over decompositions and let
$m\to\infty$.
\end{proof}

\section{Spectral extensions and their geometry}\label{sec:geometry}

An \emph{isometric embedding} preserves every pairwise distance.
An \emph{exact extension} of a spectral space adds positions while
preserving $H(T;x)$ for every tensor at every old placement.

\begin{lemma}[Restriction through an auxiliary factor]
\label{lem:auxiliary-factor}
Let $x_1,\ldots,x_r,p$ be positions in a spectral space.
For every nonzero $T\in\bigotimes_{i=1}^r k^{q_i}$,
\begin{equation}\label{eq:star-contraction}
 H(T;x_1,\ldots,x_r)\le\sum_i d(p,x_i)\log_2q_i.
\end{equation}
The position $p$ may coincide with some of the $x_i$.
\end{lemma}
\begin{proof}
Write $T=\sum t_{a_1\ldots a_r}e_{a_1}\otimes\cdots\otimes e_{a_r}$,
and put $I=\{i:x_i=p\}$ and $J=\{1,\ldots,r\}\setminus I$.
At position $p$ in $\boxtimes_{j\in J}E_{p x_j}(q_j)$, apply
\[
 \bigotimes_{j\in J} k^{q_j}\longrightarrow
 \bigotimes_{i\in I} k^{q_i},\qquad
 \bigotimes_{j\in J}e_{a_j}\longmapsto
       \sum_{(a_i)_{i\in I}}t_{a_1\ldots a_r}
                           \bigotimes_{i\in I}e_{a_i}.
\]
With identity maps elsewhere, this gives $T$, grouping factors at
equal positions. Empty tensor products mean $k$: when $I$ is empty,
the displayed map is the coefficient functional of $T$; when $J$
is empty, it sends $1$ to $T$. Monotonicity and additivity of $H$
on products prove the inequality, since $d(p,x_i)=0$ for $i\in I$.
\end{proof}

For fixed positions $x_1,\ldots,x_r$ and nonnegative integer
weights $w=(w_1,\ldots,w_r)$, define the \emph{format exponent}
\begin{equation}\label{eq:capacity-definition}
 g_H(w)=\sup_{\substack{m\ge1,\ m\in\mathbb Z\\
        0\ne T\in\bigotimes_i k^{2^{mw_i}}}}
       \frac{H(T;x_1,\ldots,x_r)}m.
\end{equation}
Weight zero gives a scalar factor. Write $g_\phi$ when
$H=\log_2\phi$. The auxiliary restriction gives
$g_H(w)\le\sum_iw_i d(p,x_i)$ in every exact extension;
the following theorem attains equality.

\begin{theorem}[Exact extension
 {\cite[Theorem~3.1 and its extension to arbitrary spectral spaces]{OAIgeometry}}]
\label{thm:exact-star-lower}
For a spectral space $X$, positions $x_1,\ldots,x_r\in X$,
and nonnegative integer weights $w_i$, there is an exact
extension with a position $p$ such that
\begin{equation}\label{eq:lower-star-capacity}
 g_H(w)=\sum_i w_i d(p,x_i).
\end{equation}
For a finite spectral point $\phi$, the extension can be a spectral
point $\phi'$ satisfying $\phi'(\iota_*T)=\phi(T)$ for every
old tensor $T$.
\end{theorem}

The auxiliary minimum is attained even if the tensor supremum is
not. The result includes infinite spaces, notably the Euclidean
plane: the cited proof extends larger finite sets and passes to
a simultaneous limit preserving all old values. A positive weight
bounds the auxiliary position's distance by
\eqref{eq:lower-star-capacity}; if all weights vanish, both sides
are zero.

\subsection*{Midpoints and convexity}
A \emph{geodesic segment} $[x,y]_t$, $0\le t\le1$, satisfies
$d([x,y]_s,[x,y]_t)=|s-t|d(x,y)$. A metric space is
\emph{complete} if Cauchy sequences converge. A set is
\emph{convex} if it contains each segment between its points;
the segments in the spaces below are unique. The closed convex
hull is the smallest closed convex set containing a given set.

\begin{theorem}[Geodesic extension and curvature
 {\cite[Corollary~3.4 and Theorem~4.3]{OAIgeometry}}]
\label{thm:geometric-input}
Every spectral space has an exact extension to a complete geodesic
spectral space $X$ whose distances satisfy
\begin{equation}\label{eq:CN}
 d(z,[x,y]_t)^2\le(1-t)d(z,x)^2+t d(z,y)^2
                    -t(1-t)d(x,y)^2.
\end{equation}
For each fixed tensor, logarithmic values are jointly convex:
\begin{equation}\label{eq:joint-convexity}
 H(T;[x_1,y_1]_t,\ldots,[x_r,y_r]_t)
 \le(1-t)H(T;x_1,\ldots,x_r)+tH(T;y_1,\ldots,y_r).
\end{equation}
\end{theorem}

A complete geodesic space satisfying~\eqref{eq:CN} is called
\emph{CAT(0)}, a metric form of nonpositive curvature.
In Euclidean space this inequality is an identity. In general it
bounds distances to intermediate points by the Euclidean comparison.
At $t=1/2$ it is the squared midpoint inequality proved in the
spectral setting by Claude (Anthropic)~\cite[Theorem~C.1]{Claude}.
For example, if three pairwise distances equal one, a side's
midpoint is at distance at most $\sqrt3/2$ from the third point.
The second inequality says that moving all tensor factors together
along their segments gives at most the weighted average of the two
endpoint values.

\begin{lemma}[Projection onto a closed convex set]
\label{lem:projection}
In a complete CAT(0) space $X$, every point $p$ has a unique
nearest point $q$ in each nonempty closed convex subset $Y$.
For every $v\in Y$,
\begin{equation}\label{eq:projection-inequality}
 d(p,v)^2\ge d(p,q)^2+d(q,v)^2.
\end{equation}
Thus replacing $p$ by $q$ does not increase distances to points of $Y$.
\end{lemma}
\begin{proof}
Put $a=\inf_{y\in Y}d(p,y)$ and choose $y_n\in Y$ with
$d(p,y_n)\to a$. The midpoint inequality gives
\[
 d(y_n,y_m)^2\le
 2d(p,y_n)^2+2d(p,y_m)^2-4a^2\longrightarrow0.
\]
Hence $y_n$ converges to a nearest point $q$; the same inequality
gives uniqueness. For $v\in Y$, minimality and~\eqref{eq:CN} give
\[
 d(p,q)^2\le d(p,[q,v]_t)^2
 \le(1-t)d(p,q)^2+t d(p,v)^2-t(1-t)d(q,v)^2.
\]
Rearrange, divide by $t>0$, and let $t\downarrow0$.
\end{proof}

\begin{lemma}[The format exponent in a complete space]
\label{lem:intrinsic-capacity}
For positions $x_1,\ldots,x_r$ in a complete CAT(0) spectral
space $X$ and nonnegative integer weights $w_i$,
\[
 g_H(w)=\min_{y\in X}\sum_i w_i d(y,x_i).
\]
\end{lemma}
\begin{proof}
The auxiliary restriction bounds $g_H(w)$ by every displayed sum.
Theorem~\ref{thm:exact-star-lower} extends the whole space by a
point attaining equality. Complete this extension using
Theorem~\ref{thm:geometric-input}. The old copy of $X$ is closed
by completeness and convex by uniqueness of geodesics: its old
geodesics remain geodesics in the extension. Project the new point
to $X$ by Lemma~\ref{lem:projection}. No relevant distance increases,
so the projected point still attains equality.
\end{proof}

\subsection*{Euclidean mean width}
Write $\langle x,y\rangle=x\cdot y$ for the Euclidean inner
product and $|x|=\|x\|=\sqrt{\langle x,x\rangle}$ for length.
For finite nonempty $A\subset\mathbb R^d$, $d\ge1$, and a unit vector $u$,
the \emph{width in direction $u$} is its projection length
\[
 \max_{a\in A}\langle u,a\rangle-
 \min_{a\in A}\langle u,a\rangle.
\]
The \emph{normalized mean width} $W(A)$ is its average over
directions, divided by the corresponding average for a unit
segment. Segments thus have their ordinary lengths, independently
of the ambient dimension.

Let $g$ be a standard Gaussian vector, with independent real
normal coordinates of mean zero and variance one, and let
$\mathbb E$ denote expectation. Equivalently,
\begin{equation}\label{eq:mean-width-definition}
 W(A)=\sqrt{2\pi}\,\mathbb E\max_{a\in A}\langle g,a\rangle.
\end{equation}
The Gaussian direction is uniform and independent of length;
symmetry turns the expected maximum into half the expected width,
and $\mathbb E|g_1|=\sqrt{2/\pi}$ gives the factor.
Mean width is translation invariant and depends only on the convex
hull, so we also write $W(\conv A)$. For a planar polygon it is
half the perimeter~\cite[Section~5]{OAIgeometry}, counting a segment's
perimeter as twice its length; a singleton has width zero.

\begin{theorem}[Euclidean logarithmic spectral values
 {\cite[Theorems~1.1 and 5.3]{OAIgeometry}}]
\label{thm:euclidean-prices}
Over every field, Euclidean space of every finite dimension admits
compatible logarithmic spectral values with its usual distances and
\[
 \delta(S)=W(S)
\]
for each finite nonempty $S$. Thus on a set of positive diameter,
$H(T;x)=W(S)\log_2\phi_S(T)$ for a spectral point $\phi_S$.
Moreover, whenever a whole Euclidean space embeds isometrically
in a spectral space, its inherited diagonal values equal $W(S)$.
\end{theorem}

The existence assertion supplies the lower bound's spectral point;
the last assertion evaluates the Euclidean comparisons used for
the upper bound.

\section{The lower bound from an equilateral triangle}\label{sec:lower}

\begin{theorem}\label{thm:lower-universal}
For every field $k$, one has $\alpha_k\ge2/\sqrt3$.
More precisely, for every $\varepsilon>0$, there are an integer
$m\ge1$ and a tensor $T\in(k^{2^m})^{\otimes3}$ with
\[
 \AR_k(T)>(2^m)^{2/\sqrt3-\varepsilon}.
\]
\end{theorem}
\begin{proof}
Equip the Euclidean plane with the logarithmic values from
Theorem~\ref{thm:euclidean-prices}, and take an equilateral triangle
$A,B,C$ of side one. The function
\[
 y\longmapsto |y-A|+|y-B|+|y-C|
\]
is convex and unchanged by the triangle's three rotations. Averaging
the rotated images of $y$ gives the centroid, so it minimizes this
sum. Each centroid-to-vertex distance is $1/\sqrt3$, giving minimum
$\sqrt3$.

The triangle's mean width is half its perimeter, $3/2$. Its
normalized spectral point therefore satisfies
\[
 H(T;A,B,C)=\frac32\log_2\phi(T).
\]
Lemma~\ref{lem:intrinsic-capacity}, with weights $(1,1,1)$, gives
\begin{equation}\label{eq:equilateral-capacity}
 \sup_{\substack{m\ge1\\0\ne T\in(k^{2^m})^{\otimes3}}}
       \frac{\log_2\phi(T)}m
       =\frac{\sqrt3}{3/2}=\frac2{\sqrt3}.
\end{equation}
Since $\phi(T)\le\AR_k(T)$, finite tensors approaching this
supremum prove the theorem.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=3.4,every node/.style={font=\small}]
 \coordinate (A) at (0,0);
 \coordinate (B) at (1,0);
 \coordinate (C) at (0.5,0.8660254);
 \coordinate (O) at (0.5,0.2886751);
 \draw (A)--(B)--(C)--cycle;
 \draw[dashed] (O)--(A) (O)--(B) (O)--(C);
 \fill (A) circle (0.45pt) node[below left] {$A$};
 \fill (B) circle (0.45pt) node[below right] {$B$};
 \fill (C) circle (0.45pt) node[above] {$C$};
 \fill (O) circle (0.4pt) node[right] {$o$};
 \node at (0.5,-0.15) {$|A-B|=1$};
\end{tikzpicture}
\caption{The unit equilateral triangle and its centroid.}
\label{fig:lower-triangle}
\end{figure}

\Needspace{20\baselineskip}
\subsection*{Large formats and generic tensors}
\begin{corollary}\label{cor:generic-lower}
Fix $k$ and $\varepsilon>0$. For every sufficiently large $n$,
\[
 \{T\in(k^n)^{\otimes3}:\AR_k(T)>n^{2/\sqrt3-\varepsilon}\}
\]
is nonempty and Zariski open. It is dense when $k$ is infinite;
over $\mathbb R$ or $\mathbb C$, its complement has Lebesgue
measure zero.
\end{corollary}
\begin{proof}
Choose a tensor $T$ of side length $a\ge2$ with
$\log_a\AR_k(T)>2/\sqrt3-\varepsilon/2$. For larger $n$, pad
$T^{\boxtimes m}$ to side length $n$, where
$m=\lfloor\log_a n\rfloor$. Powers multiply asymptotic rank and
padding preserves it, so its exponent is
\[
 \frac{m\log\AR_k(T)}{\log n}
 \longrightarrow\log_a\AR_k(T)>2/\sqrt3-\varepsilon/2.
\]
This proves nonemptiness for all sufficiently large $n$.
Asymptotic rank sublevel sets in a fixed format are Zariski closed
\cite[Theorem~2]{CHNVZ}. The displayed complement is therefore open;
density and the measure assertion follow from the corresponding
facts for a proper algebraic subset of affine space.
\end{proof}

\section{A minimizing extension and its tangent cone}\label{sec:tangent}

Fix a spectral point $\phi$ on the original positions $a_1,a_2,a_3$.
Extend it to a complete CAT(0) spectral space. By
Lemma~\ref{lem:intrinsic-capacity}, there is a point $o$ attaining
\begin{equation}\label{eq:actual-hub}
 L:=g_\phi(1,1,1)=\min_x\sum_{i=1}^3d(x,a_i).
\end{equation}
Such a minimizer is a \emph{Fermat point}. Projection lets us
choose $o$ in the closed convex hull of the three positions.
The auxiliary restriction gives $\phi(T)\le n^L$ for every
$T\in(k^n)^{\otimes3}$, so we must prove $L\le\beta_*$.

\begin{lemma}[Adjoining a position in a convex hull]
\label{lem:convex-hull-insertion}
For a finite nonempty set $A$ in a geodesic spectral space with
jointly convex logarithmic values, and $o$ in its closed convex hull,
$\delta(A\cup\{o\})=\delta(A)$. In particular, the diagonal on
$\{o,a_1,a_2,a_3\}$ has logarithmic value one.
\end{lemma}
\begin{proof}
Keep the old diagonal factors fixed and move the extra factor.
Its value is convex and continuous by~\eqref{eq:joint-convexity}
and~\eqref{eq:transport}. At an old position, a repeated diagonal
label can be inserted or removed by a local linear map, so the
value is $\delta(A)$. It is therefore at most $\delta(A)$ on
the closed convex hull. Forgetting the extra factor proves the
reverse inequality.
\end{proof}

\subsection*{Angles and the tangent cone}
For $x,y\ne o$, the Euclidean triangle with side lengths
$d(o,x),d(o,y),d(x,y)$ defines the \emph{comparison angle}
\[
 \cos\overline\angle_o(x,y)
 =\frac{d(o,x)^2+d(o,y)^2-d(x,y)^2}{2d(o,x)d(o,y)}.
\]
As $x,y$ approach $o$ along fixed geodesics, these angles converge
to their \emph{angle at $o$}. Identify directions of angle zero
and complete the angular metric space. The result is the
\emph{space of directions}, or \emph{link}, $\Sigma=\Sigma_oX$,
with metric $d_\Sigma$ taking values in $[0,\pi]$.

The \emph{tangent cone} $C=T_oX$ consists of an apex $0$ and
pairs $(r,e)$, written $re$, with $r>0$ and $e\in\Sigma$.
Its metric is
\begin{equation}\label{eq:cone-metric}
 d_C(re,sf)^2=r^2+s^2-2rs\cos d_\Sigma(e,f).
\end{equation}
Write $|v|=d_C(0,v)$ for radial length. Scalar multiplication
means radial dilation; addition is used only in identified
Euclidean subspaces.

For complete CAT(0) spaces, $\Sigma$ is CAT(1) and $C$ is
CAT(0)~\cite[II.3.18--19]{BH}. CAT(1) compares triangles of
perimeter less than $2\pi$ with triangles on the unit sphere.
In particular, directions at distance less than $\pi$ have a
unique shortest arc; at distance $\pi$ an arc need not exist.
The tangent-cone construction also applies to CAT(1) spaces
\cite[Definition~2.60 and Theorem~2.61]{KK}.

\subsection*{Limits of logarithmic spectral values}
We use limits both when magnifying near $o$ and when moving a
basepoint far along a ray. Each limit retains distances and all
logarithmic tensor values simultaneously.
Choose a generalized limit on bounded real sequences that agrees
with ordinary limits and preserves finite sums, products and
inequalities. A \emph{nonprincipal ultrafilter} provides such a
choice and ignores changes to finitely many terms.

For spaces with chosen basepoints, consider sequences at bounded
distance from those basepoints. Take generalized limits of their
pairwise distances and identify sequences at limiting distance
zero. This is the \emph{pointed ultralimit}. Transport bounds
fixed-tensor values and makes their limits independent of the
representatives. On each finite support of positive limiting
diameter, the tree bounds keep the diagonal normalization positive
and bounded, so the spectral axioms pass to the limit.

\Needspace{11\baselineskip}
\begin{lemma}[Logarithmic values on the tangent cone]\label{lem:tangent-prices}
The cone $C=T_oX$ carries compatible logarithmic spectral values $H_o$.
For each nonzero tensor $T$, they are jointly convex along geodesics
and homogeneous under dilation:
\begin{equation}\label{eq:tangent-homogeneity}
 H_o(T;cv_1,\ldots,cv_r)=cH_o(T;v_1,\ldots,v_r)
 \qquad(c\ge0).
\end{equation}
If $v_i$ is represented by a geodesic $\gamma_i$ starting at $o$
with speed $|v_i|$, then
\begin{equation}\label{eq:tangent-price-limit}
 H_o(T;v_1,\ldots,v_r)
   =\lim_{t\downarrow0}\frac{H(T;\gamma_1(t),\ldots,\gamma_r(t))}{t}.
\end{equation}
\end{lemma}
The tensor coefficients are fixed throughout this limit. The proof
is in Appendix~\ref{app:tangent-proof}.

\subsection*{The diagonal bound and normalization}
Put $\rho_i=d(o,a_i)$. When $\rho_i>0$, let $e_i$ be the
direction towards $a_i$ and put $\widehat v_i=\rho_ie_i\in C$;
otherwise put $\widehat v_i=0$.
Thus $L=\rho_1+\rho_2+\rho_3$. Write $\delta_C$ for the
binary-diagonal values of $H_o$.
The diagonal on $(o,a_1,a_2,a_3)$ has value one by
Lemma~\ref{lem:convex-hull-insertion}. Contracting its positions
towards $o$ and using~\eqref{eq:joint-convexity} and
\eqref{eq:tangent-price-limit} gives
\begin{equation}\label{eq:retained-apex-budget}
 \delta_C(\{0,\widehat v_1,\widehat v_2,\widehat v_3\})\le1.
\end{equation}

\begin{lemma}[Angles at a minimizing position]\label{lem:hub-angles}
If $o$ is an original position, then $L\le2/\sqrt3$.
Otherwise all $\rho_i$ are positive and
\begin{equation}\label{eq:hub-stationarity}
 \sum_{i=1}^3\cos d_\Sigma(b,e_i)\le0
 \qquad(b\in\Sigma).
\end{equation}
Every pair angle $\theta_{ij}=d_\Sigma(e_i,e_j)$ then belongs
to $[2\pi/3,\pi]$. Moreover,
$d_C(\widehat v_i,\widehat v_j)\le d_X(a_i,a_j)$.
\end{lemma}
\begin{proof}
When all $\rho_i>0$, moving $o$ a distance $t$ in a unit direction $b$ changes its
distance to $a_i\ne o$ by
$-t\cos d_\Sigma(b,e_i)+o(t)$~\cite[II.3.6]{BH}.
Minimality gives~\eqref{eq:hub-stationarity} for geodesic directions
and hence, by continuity, for every direction. If a pair angle
were less than $2\pi/3$, its arc midpoint would contribute more
than one from those two cosines, contradicting the inequality
since the third is at least $-1$.

If $o=a_1$ and $\rho_2,\rho_3>0$, the first distance instead
has derivative $1$. The same bisector argument gives
$d_\Sigma(e_2,e_3)\ge2\pi/3$, and hence
\[
 d_C(\widehat v_2,\widehat v_3)\ge
 \sqrt{\rho_2^2+\rho_3^2+\rho_2\rho_3}
 \ge\frac{\sqrt3}{2}(\rho_2+\rho_3).
\]
Convexity of distance under contraction gives
$d_C(\widehat v_i,\widehat v_j)\le d_X(a_i,a_j)\le1$ for
every pair, proving the asserted bound on $L$. If another radius
vanishes, $L\le1$.
\end{proof}

The vertex case is below the target. Otherwise write $H=H_o$
and $\delta=\delta_C$, and normalize by
\[
 r_i=\frac{\rho_i}{L},\qquad
 v_i=\frac{\widehat v_i}{L}=r_i e_i,\qquad \eta=\frac1L.
\]
Homogeneity gives
\begin{equation}\label{eq:normalized-tangent-budget}
 r_1+r_2+r_3=1,\qquad \delta(\{0,v_1,v_2,v_3\})\le\eta.
\end{equation}
The angles and~\eqref{eq:hub-stationarity} are unchanged.
Denote this initial radial vector by $r^0=(r_1,r_2,r_3)$.
We next vary the lengths while keeping the directions fixed.

\section{Radial minimization and derivative bounds}\label{sec:radial}

Keep the three directions fixed and vary their radii within the
same spectral cone. At a minimum of the normalized diagonal value,
the three radial derivatives will agree. Polynomial multiplication
supplies the regularity and derivative bounds needed to prove this.

Take \(k\) algebraically closed; Section~\ref{sec:spectrum} supplies
the field reduction. Radii and derivatives are real, while tensor
coefficients and restrictions are over \(k\).

\subsection*{One diagonal function on the three rays}

Fix the complete homogeneous spectral cone from
Section~\ref{sec:tangent}, its apex \(0\), and the three unit directions
\(e_1,e_2,e_3\). For \(r=(r_1,r_2,r_3)\in[0,\infty)^3\), define
\[
 F(r)=\delta(\{0,r_1e_1,r_2e_2,r_3e_3\}).
\]
This is the binary diagonal's logarithmic value at the four positions;
repeating a position does not change it.

The function \(F\) is continuous, convex, homogeneous of degree one,
coordinatewise nondecreasing, and separately \(1\)-Lipschitz.
Convexity and homogeneity follow from their placement versions.
A shorter point on a ray lies between its longer point and \(0\);
convex-hull insertion proves monotonicity. Transport of the one
moving binary factor proves the Lipschitz bound.

The supported diagonal satisfies \emph{intersecting submodularity}:
for finite sets of positions \(A,B\) with \(A\cap B\ne\varnothing\),
\[
 \delta(A)+\delta(B)\ge
          \delta(A\cup B)+\delta(A\cap B).
\]
This is an algebraic consequence of multiplication of several
polynomials, with all input factors kept separate
\cite[notes C989--C990]{SwarmRadial}. Applied to radial placements,
it gives
\begin{equation}\label{eq:radial-submodularity}
 F(r)+F(s)\ge F(r\vee s)+F(r\wedge s).
\end{equation}
Here \(\vee,\wedge\) mean coordinatewise maximum and minimum.
Indeed, freely insert the smaller radial points into both finite
sets. They share \(0\), their union has value \(F(r\vee s)\),
and their intersection contains the set for \(F(r\wedge s)\).
We write \(F_i=\partial F/\partial r_i\)
and \(F_{ij}=\partial^2F/(\partial r_i\partial r_j)\) when these
derivatives exist; the matrix \(\nabla^2F=(F_{ij})\) is the Hessian.
In particular, wherever second derivatives exist,
\[
 F_{ij}\le0\qquad(i\ne j).
\]
The apex remains a Fermat point when the three positive radii vary:
the directional derivatives of the distance sum depend only on the
directions, so remain nonnegative; convexity proves minimality.
Its cost is \(\sum_i r_i\). Projection shows that the apex belongs
to the closed convex hull of the tips;
free insertion makes \(F(r)\) their diagonal value as well.

Lemma~\ref{lem:intrinsic-capacity} consequently identifies the
format exponent of the normalized spectral point at these tips as
\begin{equation}\label{eq:radial-exact-capacity}
 \frac{r_1+r_2+r_3}{F(r)}.
\end{equation}
Thus any already proved universal bound \(\alpha_k\le\alpha_0\)
gives the pointwise estimate
\begin{equation}\label{eq:prior-radial-floor}
 F(r)\ge\frac{r_1+r_2+r_3}{\alpha_0}.
\end{equation}
\subsection*{The tensor input: a profile of polynomial multiplication}

Fix \(r_i>0\), and write \(D=F(r)\).
Place three polynomial inputs at \(r_i e_i\) and their output at \(0\).
For integers \(L_i\ge1\), the coefficient tensor of multiplication is
\[
 M(L_1,L_2,L_3)=
 \sum_{0\le d_i<L_i}
 e_{d_1}\otimes e_{d_2}\otimes e_{d_3}
             \otimes e_{d_1+d_2+d_3}.
\]
In the standard coefficient bases, this tensor multiplies three
polynomials of degrees below \(L_1,L_2,L_3\), retaining every output
coefficient. Its three input factors remain separate.

In the formulas about this tensor, use natural logarithms:
put \(\mathcal H=(\ln2)H\). The distance normalization remains fixed,
so a \(q\)-dimensional identity between two positions has value
\(d(x,y)\ln q\), and a common \(q\)-label at this placement has
value \(D\ln q\).
The continuum theorem for polynomial multiplication
\cite[subsection ``The continuum profile'']{OAImm}
gives a function \(P=P_r\)
on \(x_i>0\), defined by
\begin{equation}\label{eq:multiplier-profile}
 \mathcal H(M(L_1,L_2,L_3))
       =D\ln N+P(x)+o(1)
 \quad\text{as }N\to\infty,\quad L_i/N\longrightarrow x_i>0.
\end{equation}
The widths \(x_i\) describe polynomial degrees; the radii \(r_i\)
describe factor positions. They are independent variables.

For positive coefficients \(f_i\), define
\begin{equation}\label{eq:radial-energy-definition}
 Q(f)=D+\sup_{x_i>0}\bigl(P(x)-f\cdot x\bigr).
\end{equation}
Here \(f\cdot x=\sum_i f_ix_i\) penalizes large widths; \(Q\)
records the best remaining value and is finite and convex.

\begin{theorem}[Polynomial multiplication input {\cite{OAImm,SwarmRadial}}]
\label{thm:multiplier-input}
At every positive radial placement, the profile $P$ and energy $Q$
defined above have the following properties.
\begin{enumerate}
 \item \(P\) is finite and concave on the positive orthant,
 and \(P(cx)=P(x)+D\ln c\). With the other widths fixed,
 \(P(x)\) tends to infinity as any one width tends to infinity.
 \item With only \(x_i\) varying, the function
 \(\exp(P(x)/r_i)\) is concave.
 \item Writing \(\boldsymbol1=(1,1,1)\), the same placement has
 \begin{equation}\label{eq:radial-energy-identity}
 Q(f)-Q(\boldsymbol1)
 =\int_0^\infty
   \left[
    F\left(\frac{r_1}{f_1+t},\frac{r_2}{f_2+t},
                        \frac{r_3}{f_3+t}\right)
          -\frac{D}{1+t}
   \right]dt .
 \end{equation}
\end{enumerate}
\end{theorem}
No regularity of $F$ is presumed. Synchronized coefficient blocks
give concavity of \(\exp(P/D)\), hence of \(P\); comparison of
successive degrees in one input gives the stronger scale \(r_i\).
The corresponding large-input comparison gives positive growth.
The energy identity is the homogeneous radial specialization in
\cite[note C1004]{SwarmRadial} of the continuum energy construction
in~\cite[subsection ``From degrees to widths'']{OAImm}, with our
logarithm convention. Its integrand is \(O((1+t)^{-2})\) by the
radial Lipschitz bound, so the integral converges.

\subsection*{Regularity from a supporting linear function}

A vector \(p\) is a \emph{subgradient} of the convex function \(F\)
at \(r\) if
\[
 F(z)\ge F(r)+p\cdot(z-r)\qquad(z_i>0).
\]
It gives a supporting affine function from below.
For a concave function, the reverse inequality defines a
\emph{supergradient}. Write $\partial F(r)$ for the set of
subgradients at $r$. The radial properties above imply
\(0\le p_i\le1\) for every subgradient, and homogeneity gives
\(p\cdot r=F(r)\).

For a real symmetric matrix $B$, we write $B\succeq0$ when
$x^{\mathsf T}Bx\ge0$ for every real vector $x$; such a matrix is
\emph{positive semidefinite}. It is \emph{positive definite} when the
inequality is strict for $x\ne0$. The notation
$B\succeq C$ means $B-C\succeq0$, and $\operatorname{diag}(b_i)$
denotes the diagonal matrix with entries $b_i$.

\Needspace{16\baselineskip}
\begin{lemma}[Radial regularity]\label{lem:radial-regularity}
Suppose \(r_i>0\) and \(F\) has a subgradient \(p\) at \(r\) with
\[
 p_i>0,\qquad p_1+p_2+p_3>2.
\]
Then \(F\) is differentiable at \(r\). It is \(C^{1,1}\) on a
neighborhood of \(r\): its gradient exists there and is locally
Lipschitz.
At almost every point of this neighborhood, put
\[
 p_i=F_i,\qquad g_i=r_ip_i,\qquad
 D_r=\operatorname{diag}(r_1,r_2,r_3).
\]
Then the positive definite matrix
\begin{equation}\label{eq:radial-inverse-matrix}
 A=\operatorname{diag}(g_1,g_2,g_3)
          +\tfrac12D_r(\nabla^2F)D_r
\end{equation}
satisfies
\begin{equation}\label{eq:radial-inverse-diagonal}
 (A^{-1})_{ii}\ge\frac1{r_i}\qquad(i=1,2,3).
\end{equation}
\end{lemma}

The proof combines the three coordinate concavity bounds into
a strict quadratic estimate, then uses convex duality and the energy
identity~\cite{SwarmStationary}; see Appendix~\ref{app:radial-regularity}.

\subsection*{Choosing the radii}

\begin{proposition}[A stationary minimizing configuration]
\label{prop:radial-minimizer}
A counterexample to a proposed universal exponent
\(\beta>2/\sqrt3\) gives three Fermat rays and positive radii
\(r_i\), with \(\sum_i r_i=1\), for which
\[
 h:=F(r)=\min_{\substack{s_i\ge0\\\sum_i s_i=1}}F(s)
       <\frac1\beta,\qquad
 F_1(r)=F_2(r)=F_3(r)=h.
\]
\end{proposition}
\begin{proof}
The initial tangent configuration has
\(F(r^{\,0})\le\eta<1/\beta\) by
\eqref{eq:normalized-tangent-budget}.
Minimize \(F\) on the closed radius simplex.
On a face, the surviving tips have mutual angle at least
\(120\) degrees. Restricting their diagonal to the identity
between them gives
\[
 F(0,b,c)\ge\sqrt{b^2+bc+c^2}
               \ge\frac{\sqrt3}{2}(b+c).
\]
At a simplex vertex the value is one. Since
\(1/\beta<\sqrt3/2\), the minimum occurs at positive radii.

Homogeneity and the simplex minimum give
\(F(s)\ge h\sum_i s_i\) for every positive \(s\), with equality
at the chosen \(r\). Thus \(h\boldsymbol1\) is a subgradient.
The previously proved bound
\(\alpha_k\le3\sqrt3/4<3/2\)~\cite{Liu}, applied through
\eqref{eq:prior-radial-floor}, gives \(h>2/3\).
Lemma~\ref{lem:radial-regularity} proves differentiability,
and its unique subgradient is \(h\boldsymbol1\).
\end{proof}

We sort the radii and their angular labels only after minimizing.
Equal sorted radii are therefore interior cases of this argument.

\subsection*{An inequality for the weighted derivatives}

At a differentiable positive placement write
\[
 p_i=F_i,\qquad g_i=r_ip_i,\qquad u_i=1-p_i.
\]
The quantities \(g_i\) are the \emph{weighted derivatives};
Euler's identity is \(\sum_i g_i=F(r)\).
The nonnegative \(u_i\) measure the difference between the
derivative and its upper bound one.

\begin{lemma}\label{lem:grounded-curvature}
In an open region with \(p_i>0\) and \(\sum_i p_i>2\),
\(F\) is locally \(C^{1,1}\). At almost every point put
\[
 \lambda_{ij}=-\tfrac12r_ir_jF_{ij}\ge0\quad(i\ne j).
\]
For distinct \(i,j,k\),
\begin{equation}\label{eq:weighted-schur-bound}
 r_i u_i\ge
 \frac{\lambda_{ij}g_j}{\lambda_{ij}+g_j}
       +\frac{\lambda_{ik}g_k}{\lambda_{ik}+g_k}.
\end{equation}
If \(g_j,g_k\ge B>r_i u_i\), then
\begin{equation}\label{eq:grounded-coordinate-bound}
 0\le F_{ii}\le
       \frac{2B u_i}{r_i(B-r_i u_i)}.
\end{equation}
The corresponding integrated inequalities hold on every
coordinate segment with an open neighborhood in this region
and with the indicated strict denominator conditions.
\end{lemma}
\begin{proof}
Homogeneity gives \((\nabla^2F)r=0\). Thus, writing
$\mathbf e_i$ for the standard coordinate vectors,
\[
 \tfrac12D_r(\nabla^2F)D_r
 =\sum_{i<j}\lambda_{ij}
       (\mathbf e_i-\mathbf e_j)(\mathbf e_i-\mathbf e_j)^{\mathsf T}.
\]
Delete the edge term \(\lambda_{jk}\) from this matrix. This
decreases the positive definite matrix \(A\), so increases
its inverse in positive-semidefinite order.
Taking the Schur complement of the \(j,k\) entries gives
\[
 \frac1{(A^{-1})_{ii}}
 \ge g_i+
 \frac{\lambda_{ij}g_j}{\lambda_{ij}+g_j}
       +\frac{\lambda_{ik}g_k}{\lambda_{ik}+g_k}.
\]
By \eqref{eq:radial-inverse-diagonal}, the left side is at most
\(r_i\), proving \eqref{eq:weighted-schur-bound}.

Put \(X=\lambda_{ij}+\lambda_{ik}=r_i^2F_{ii}/2\).
Monotonicity in \(g_j,g_k\) and direct fraction addition give
\[
 r_iu_i\ge
 \frac{B\lambda_{ij}}{B+\lambda_{ij}}
       +\frac{B\lambda_{ik}}{B+\lambda_{ik}}
 \ge\frac{BX}{B+X}.
\]
Solving this inequality proves
\eqref{eq:grounded-coordinate-bound}.
Integrate first on almost every parallel coordinate line, then
pass to any prescribed compact segment by continuity of the
gradient and the strict denominator conditions.
\end{proof}

A convenient sufficient condition for this regular region is
\[
 F(r)>\max\{r_1+r_2,r_1+r_3,r_2+r_3\}.
\]
Each omitted-input diagonal is bounded by its two remaining
radii, so every subgradient has positive coordinates. Also,
\[
 (\min_i r_i)\sum_i(1-p_i)
 \le\sum_i r_i(1-p_i)=\sum_i r_i-F(r)<\min_i r_i.
\]
Hence \(\sum_i p_i>2\). The endpoint tests verify these strict
inequalities on every segment using derivative bounds.

\subsection*{Controlling the integral along a shortening}

Hold radii \(r_j,r_k\) fixed and let the selected radius be \(t\).
Write
\[
 u(t)=1-F_i(t,r_j,r_k),\qquad
 g_j(t)=r_jF_j(t,r_j,r_k),\qquad
 g_k(t)=r_kF_k(t,r_j,r_k).
\]
Assume the whole segment has an open neighborhood in the
regular region above. Submodularity says that the neighboring
weighted derivatives increase when \(t\) decreases.

\begin{lemma}[A monotone product]\label{lem:radial-product}
On every such segment with positive neighboring weighted
derivatives, the function
\begin{equation}\label{eq:radial-product}
 t\longmapsto \frac{t^2u(t)}{g_j(t)g_k(t)}
\end{equation}
is nondecreasing.
\end{lemma}
\begin{proof}
At a second-order point put
\(x=\lambda_{ij}\), \(y=\lambda_{ik}\), \(d=tu(t)\).
Equation~\eqref{eq:weighted-schur-bound} gives
\[
 d\ge\frac{xg_j}{x+g_j}+\frac{yg_k}{y+g_k}
       \ge x+y-d(x/g_j+y/g_k).
\]
For the second inequality, each term in the first sum is at
most \(d\), so \(x/(x+g_j)\le d/g_j\), and similarly for \(y\).
Since $g_j'=-2x/t$, $g_k'=-2y/t$, and $u'=-2(x+y)/t^2$,
the derivative of \eqref{eq:radial-product} is
\[
 \frac{2}{g_jg_k}
       \bigl[d-x-y+d(x/g_j+y/g_k)\bigr]\ge0.
\]
No division by \(u\) was used. Integration on nearby lines
and continuity give the assertion on the prescribed segment.
\end{proof}

Start at \(t=a>0\), first supposing \(q=u(a)>0\).
Write the two initial neighboring weighted derivatives as
\(b\) and \(\rho_{\mathrm{act}}^2b\), where \(b>0\) and \(\rho_{\mathrm{act}}\ge1\).
For a shortening to \(t<a\), put $J(t)=\int_t^a u(v)\,dv$.
Integration of \(F_i=1-u\) gives
\begin{equation}\label{eq:shortening-integral-identity}
 F(a,r_j,r_k)=F(t,r_j,r_k)+(a-t)-J(t).
\end{equation}
A geometric lower bound at the shortened endpoint and an upper
bound for $J$ therefore bound the initial value from below. The
following estimate retains both neighboring derivatives~\cite{Swarm11969}.

\Needspace{24\baselineskip}
\begin{lemma}[The two initial weighted derivatives]
\label{lem:unequal-product-integral}
Let \(B\le b\) be positive and choose \(1\le\rho\le\rho_{\mathrm{act}}\).
Put \(\mu=aq/B\), and suppose \(0<\mu<1\).
Define
\[
 z_1=\frac{\rho\mu}{\rho-1+\mu},\qquad
 m_1=\frac{\mu}{z_1}=\frac{\rho-1+\mu}{\rho}.
\]
For an endpoint \(z=t/a\), the integral is bounded as follows:
\begin{enumerate}
 \item If \(z_1\le z\le1\), then
 \begin{equation}\label{eq:unequal-integral-first}
 J(az)\le aq\,
          \frac{(1-\mu)(1-z)}{z-\mu}.
 \end{equation}
 \item If \(z<z_1\) and the equation
 \begin{equation}\label{eq:unequal-integral-root}
 z v e^{-v}=\mu e^{-m_1}
 \end{equation}
 has a solution \(m_1\le v<1\), then
 \begin{equation}\label{eq:unequal-integral-second}
 J(az)\le
 B\left\{\rho^2
       \left[\frac{zv(2-v)}{\mu}-1\right]-1+\mu\right\}.
 \end{equation}
\end{enumerate}
A known upper bound for \(q\) may replace its actual value,
provided the displayed branch conditions are checked.
If \(q=0\), then \(J=0\) on every inward segment satisfying the hypotheses.
\end{lemma}
\begin{proof}
Let $Z$ be the sum of the two neighboring derivative increments.
For fixed $Z$, their product is largest by increasing the smaller
one until they agree, then increasing both equally. The ratio to
the initial product is at most
\[
 \Pi_\rho(w)=
 \begin{cases}
 1+w,&0\le w\le\rho^2-1,\\[2mm]
 (1+\rho^2+w)^2/(4\rho^2),&w\ge\rho^2-1,
 \end{cases}
 \qquad w=Z/b.
\]
This increases in $w$ and decreases in $\rho$, so the lower
bounds $B,\rho$ preserve the upper estimate. Put
\[
 R(z)=\sqrt{u(az)/q},\qquad
 I(z)=J(az)/(aq)=\int_z^1R(v)^2\,dv.
\]
Euler gives $Z=aq[zR(z)^2-1+I(z)]$. Lemma~\ref{lem:radial-product}
therefore yields
\begin{equation}\label{eq:product-volterra}
 z^2R(z)^2\le
 \Pi_\rho\bigl(\mu[zR(z)^2-1+I(z)]\bigr).
\end{equation}
The first branch of its equality solution is
\[
 R_+(z)=\frac{1-\mu}{z-\mu},\qquad
 I_+(z)=\frac{(1-\mu)(1-z)}{z-\mu}.
\]
At $z=z_1$ it reaches $zR_+=\rho$. Thereafter set
$R_+=\rho v/\mu$, where~\eqref{eq:unequal-integral-root} gives
$v'=-v/[z(1-v)]$. The solutions agree at $z_1$; integrating
$I_+'=-R_+^2$ gives the two stated bounds.

Here is why the equality solution is an upper bound.
For \(zR\ge1\), invert \(\Pi_\rho\) in
\eqref{eq:product-volterra} and move the term
\(\mu zR^2\) to the left. The left side becomes
\[
 \begin{cases}
 z(z-\mu)R^2-1,&zR\le\rho,\\
 2\rho zR-\mu zR^2-1-\rho^2,&zR\ge\rho.
 \end{cases}
\]
These pieces and their derivatives agree at the join and increase
strictly with $R$ for $z>\mu$, $R<\rho/\mu$. Write
$x_+=\max\{x,0\}$ for the positive part. On compact parts
of this branch, comparison with equality bounds $(R-R_+)_+$ by
a constant times its integral to one. Gronwall's inequality makes
it zero. Continuity prevents crossing $R=\rho/\mu$ while the
certified root has $v<1$. When $zR<1$, the bound is automatic
because $zR_+\ge1$. This covers the joining point as well.

The profile $R_+$ is nondecreasing in $\mu$: differentiate its
rational first branch, and on the second use
\[
 \partial_\mu\ln R_+
   =\frac{v-\mu/\rho}{\mu(1-v)}\ge0.
\]
Continuity preserves this direction across the join. Since
$J\le aq\int_z^1R_+^2$, increasing the initial deficit is safe
when the branch conditions hold. If $q=0$, the nonnegative
product~\eqref{eq:radial-product} is at most its initial value
zero on the inward segment, so $u=J=0$.
\end{proof}

At the stationary placement of
Proposition~\ref{prop:radial-minimizer},
\[
 q=1-h,\qquad
 g_j=r_jh,\qquad g_k=r_kh.
\]
A prior lower bound for $h$ bounds $q$ above and the two weighted
derivatives below; their ratio is the ratio of the radii.
Table~\ref{tab:bound-dependencies} records these prior bounds.

\subsection*{Updating the permissible height}

Suppose $h_-\le h\le h_+$ and a shortening by $T>0$ has endpoint
lower bound $E$. Under the trial $q=1-h\le q_0$,
Lemma~\ref{lem:unequal-product-integral} supplies $\overline J(q_0)$
when its regularity and branch conditions hold. Equation
\eqref{eq:shortening-integral-identity} gives
\[
 h\ge E+T-\overline J(q_0).
\]
If this exceeds $h_+$, then $q>q_0$ and $h<1-q_0$. Replace
$h_+$ by $\min\{h_+,1-q_0\}$ in subsequent tests. The common
initial derivative $h$ makes the update valid for every radius;
each update is a finite implication.

\section{Euclidean lower bounds for the diagonal}
\label{sec:comparisons}
We now obtain explicit lower bounds for the same diagonal function $F$.
Put $v_i=r_ie_i$. The rays stay fixed; unless a normalization is stated,
the radii may be any positive numbers.

\subsection*{The five parameters and a quadratic inequality}
Relabel a minimizing radial vector, and the directions with it, so that
$r_1\le r_2\le r_3$. The third radius is $r_3=1-r_1-r_2$.
For each pair define its angular weight
\begin{equation}\label{eq:five-variables}
 w_{ij}=-\cos\theta_{ij}-\frac12\in[0,1/2].
\end{equation}
The three distances between the tips are
\begin{equation}\label{eq:tangent-sides}
 d_{ij}(r)=\sqrt{r_i^2+r_j^2+(1+2w_{ij})r_ir_j}.
\end{equation}
Thus the normalized parameters lie in the closed region
\begin{equation}\label{eq:closed-root}
 \mathcal D=\left\{
 (r_1,r_2,w_{12},w_{13},w_{23}):
 \begin{array}{l}
 0\le r_1\le r_2\le1-r_1-r_2,\\
 0\le w_{12},w_{13},w_{23}\le1/2
 \end{array}\right\}.
\end{equation}
In particular, $r_1\le1/3$ and $r_2\le1/2$. We allow boundary
points and parameters not realized by a spectral space: excluding
this larger domain suffices. A \emph{box} is a product of closed intervals.

\begin{theorem}[Amanov--van den Berg--Zuiddam
 {\cite[Proposition~4.14]{ABZ}}]\label{thm:ordinary-price}
Let $\psi$ be a spectral point on three positions, and put
$b_{ij}=\log_2\psi(E_{ij}(2))$. Then, for all $a_i\ge0$,
\[
 4\sum_{i<j} b_{ij}a_i a_j\le(a_1+a_2+a_3)^2.
\]
\end{theorem}

Over $\mathbb C$, Uzna\'nski~\cite[Proposition~5.2, equation~(22)]{Uzn}
proved the equivalent angular condition
$\sum_{i<j}\arccos\sqrt{b_{ij}}\ge\pi/2$.
We use the all-field quadratic form above.

Normalize the logarithmic values on our three tips by their diagonal
value $F(r)$. Their spectral point has $b_{ij}=d_{ij}(r)/F(r)$.
Consequently, for every $a_i\ge0$ with $\sum_i a_i=1$,
\begin{equation}\label{eq:price-constraint}
 4\sum_{i<j} a_i a_jd_{ij}(r)\le F(r).
\end{equation}
For $a_i=1/3$ this gives $\sum_{i<j}d_{ij}(r)\le9F(r)/4$.
If all three pair angles are $\pi$, then the distance sum is
$2\sum_i r_i$, so $F(r)\ge8\sum_i r_i/9$. This case already
exceeds the trial height in the upper-bound proof, so the remaining
comparisons may choose a pair with angle less than $\pi$.

\subsection*{Mean width on a Euclidean halfspace}

The comparisons below may occupy only a halfspace. The Euclidean
value theorem still gives the lower bound we need.

\begin{lemma}\label{lem:halfspace-mean-width}
Suppose a Euclidean halfspace $E_+\subseteq E=\mathbb R^d$
embeds isometrically in a geodesic spectral space with jointly
convex logarithmic values. For every finite nonempty $A\subseteq E_+$,
\[
 \delta(A)\ge W(A).
\]
\end{lemma}

\begin{proof}
Let $n$ be the inward unit normal. For any fixed nonzero tensor
$T$ and placement $x=(x_1,\ldots,x_r)$ in $E$, all positions
$x_i+tn$ lie in $E_+$ for sufficiently large $t$. Their logarithmic value
is a convex function of $t$. If the index dimensions are $q_i$,
transport to the first position bounds it by
\[
 0\le H(T;x+tn)\le
       \sum_{i=2}^r\|x_i-x_1\|\log_2q_i.
\]
A convex function bounded above on a half-line is nonincreasing.
It therefore has a limit $H_\infty(T;x)$.

These limits give a spectral space on $E$. Indeed, on a finite
support $S$ of positive diameter the diagonal normalizations lie
between $\diam S$ and a fixed spanning-tree length. The normalized
spectral axioms pass to the limit, and using one translation on
each finite union of supports proves compatibility.
Theorem~\ref{thm:euclidean-prices} now gives
$\delta_\infty(A)=W(A)$. For $A\subseteq E_+$ the translated
logarithmic value is nonincreasing from its original value, proving the
inequality.
\end{proof}

\subsection*{Comparison by moving far along a ray}
Moving far along one ray separates the radial and transverse directions
and decreases every logarithmic tensor value.

Fix a unit direction $b\in\Sigma$. The product
$\mathbb R\times T_b\Sigma$ is equipped with the metric
\[
 d\bigl((a,u),(a',u')\bigr)^2
       =(a-a')^2+d_{T_b\Sigma}(u,u')^2.
\]
For $v=re\in C$, put $\vartheta=d_\Sigma(b,e)$. If
$0<\vartheta<\pi$, let $u$ be the unit tangent direction
at $b$ along the shortest arc to $e$, and define
\begin{equation}\label{eq:general-recenter-model}
 Q_b(v)=(r\cos\vartheta,\ r\sin\vartheta\,u).
\end{equation}
For $\vartheta=0$ or $\pi$, the second coordinate is zero;
also put $Q_b(0)=0$.

\begin{lemma}[Comparison along a direction]
\label{lem:comparison-map}
The whole product $\mathbb R\times T_b\Sigma$ admits compatible,
jointly convex logarithmic spectral values $H_b$ for which
\[
 |Q_b(v)|=|v|,\qquad
 d(Q_b(v),Q_b(w))\le d_C(v,w),
\]
and, for every nonzero tensor $T$ and every finite placement,
\begin{equation}\label{eq:comparison-map-values}
 H_b(T;Q_b(v_1),\ldots,Q_b(v_r))
       \le H(T;v_1,\ldots,v_r).
\end{equation}
\end{lemma}
\begin{proof}
For $R>0$, define $Q_R(v)=2[Rb,v]_{1/2}$, where $2$ means
dilation about the cone origin. Joint convexity, homogeneity,
and the zero value when all factors are placed at $Rb$ give
\begin{equation}\label{eq:recenter-price}
 H(T;Q_R(v_1),\ldots,Q_R(v_r))
       \le H(T;v_1,\ldots,v_r).
\end{equation}
Convexity of distance gives
$d_C(Q_R(v),Q_R(w))\le d_C(v,w)$.

Take the pointed limit as $R\to\infty$, with basepoint $Rb$.
To realize the whole product in this limit, suppose
$u\in T_b\Sigma$ is represented by an
arc $\gamma_u$ starting at $b$ with speed $|u|$, represent
$(a,u)$ by
\[
 z_R(a,u)=(R+a)\gamma_u(1/R).
\]
For sufficiently large $R$ this is defined, and the cone
distance formula gives
\begin{align}
 d_C(z_R(a,u),z_R(a',u'))^2
 &= (a-a')^2+2(R+a)(R+a')
       \bigl(1-\cos d_\Sigma(\gamma_u(1/R),\gamma_{u'}(1/R))\bigr)
       \notag\\
 &\longrightarrow (a-a')^2+d_{T_b\Sigma}(u,u')^2.
 \label{eq:recenter-product-limit}
\end{align}
Completion embeds the whole product. Its geodesics are the unique
ambient geodesics, so its image is convex and the inherited values
are jointly convex.

For $0<\vartheta<\pi$, the cone over the arc from $b$ to $e$
is a Euclidean sector. In that sector, $Q_R(re)$ is the vector
sum of $Rb$ and $re$. Relative to $Rb$, its limiting coordinates
are precisely~\eqref{eq:general-recenter-model}. At angles
zero and $\pi$, the two rays form a ray or a line, and the
same formula follows directly. Thus the limit preserves each
distance from the origin and does not increase other distances.
Passing to the same limit in~\eqref{eq:recenter-price} proves
\eqref{eq:comparison-map-values} for every fixed tensor.
\end{proof}

In particular, for $w_i=Q_b(v_i)$,
\begin{equation}\label{eq:recenter-metric-budget}
 d(w_i,w_j)\le d_C(v_i,v_j),\qquad
 \delta(\{0,w_1,w_2,w_3\})\le F(r).
\end{equation}

\subsection*{The Euclidean model along a link arc}

Choose a pair $i,j$ with $\theta=\theta_{ij}<\pi$, and let $k$
be the remaining index. Let $\gamma:[0,\theta]\to\Sigma$ be
the unit-speed arc from $e_i$ to $e_j$. Put
\[
 c(t)=d_\Sigma(\gamma(t),e_k),\qquad f(t)=\cos c(t).
\]
The triangle inequality makes $c$ $1$-Lipschitz, hence differentiable
at almost every interior parameter; call these parameters \emph{regular}.
The angles from $e_k$ to both arc endpoints
are at least $2\pi/3$, so
$c(t)\ge2\pi/3-\min\{t,\theta-t\}\ge\pi/6>0$.

\Needspace{20\baselineskip}
\begin{lemma}[A Euclidean model at a regular parameter]
\label{lem:regular-link-model}
At each regular $t\in(0,\theta)$ there is a Euclidean model
\begin{align}
 w_i&=r_i(\cos t,-\sin t,0),\notag\\
 w_j&=r_j(\cos(\theta-t),\sin(\theta-t),0),\label{eq:regular-model}\\
 w_k&=r_k\bigl(f(t),f'(t),
            \sqrt{1-f(t)^2-f'(t)^2}\bigr).\notag
\end{align}
The square root is real. These points satisfy
\begin{equation}\label{eq:regular-model-bounds}
 \begin{aligned}
 W(\{0,w_i,w_j,w_k\})&\le F(r),\\
 |w_i-w_j|&=d_C(v_i,v_j),\\
 |w_\ell-w_k|&\le d_C(v_\ell,v_k)\qquad(\ell=i,j).
 \end{aligned}
\end{equation}
Furthermore,
\begin{equation}\label{eq:link-stationarity}
 f(t)\le-\cos t-\cos(\theta-t).
\end{equation}
\end{lemma}

\begin{proof}
Write $b=\gamma(t)$. The arc gives two opposite unit directions
$+$ and $-$ in $T_b\Sigma$. If $c(t)<\pi$, let $u$ point
towards $e_k$. First variation, applied in the CAT(1) link, gives
\[
 \cos\angle(+,u)=-c'(t),\qquad
 \cos\angle(-,u)=c'(t).
\]
Their two angles sum to $\pi$. If both are positive, the shortest
arcs from $+$ to $u$ and from $u$ to $-$ in the space of
directions of $\Sigma$ concatenate to an interval of length
$\pi$: its length equals the distance of its endpoints.
The cone on that interval is a Euclidean half-plane in
$T_b\Sigma$. If one angle is zero, all three directions lie on
its boundary line. Consequently the relevant part of
$\mathbb R\times T_b\Sigma$ is a Euclidean halfspace, or a
Euclidean plane in the degenerate case.

Choose its transverse coordinates so that $+$ is the positive
second coordinate and the third coordinate of $u$ is
nonnegative. Formula~\eqref{eq:general-recenter-model} gives
the displayed coordinates, since
$\sin c(t)\cos\angle(+,u)=-\sin c(t)c'(t)=f'(t)$.
The remaining component has the stated squared length.
If $c(t)=\pi$, differentiability gives $c'(t)=0$ and $f'(t)=0$;
the third image is purely radial, and the radial coordinate
together with the arc tangent line already gives a Euclidean
plane. Thus the same formulas cover this antipodal case.

Apply Lemma~\ref{lem:halfspace-mean-width}, or
Theorem~\ref{thm:euclidean-prices} in the planar case, to
\eqref{eq:recenter-metric-budget}. This proves the mean-width
and distance bounds. The base distance is preserved by
\eqref{eq:cone-metric}, because the two displayed base vectors
make angle $\theta$. Finally,
\eqref{eq:link-stationarity} is~\eqref{eq:hub-stationarity} at $b$.
\end{proof}

At a nonregular interior parameter $t_0$, take regular $t_\nu\to t_0$
and a subsequence on which the bounded derivatives converge.
The model and its inequalities pass to the limit by continuity.
This includes the midpoint. No base arc is assumed when
$\theta_{ij}=\pi$; every arc comparison requires $\theta_{ij}<\pi$.

\subsection*{Why contracting distances decreases mean width}
Contracting a model preserves a valid lower bound by the following lemma.

\begin{lemma}[Sudakov--Fernique comparison
 {\cite[Theorem~1.1]{Chatterjee}}]\label{lem:gaussian-comparison}
Let $a_1,\ldots,a_m$ and $b_1,\ldots,b_m$ be Euclidean
configurations, possibly in different dimensions. If
$|a_i-a_j|\le|b_i-b_j|$ for every $i,j$, then
$W(\{a_i\})\le W(\{b_i\})$.
\end{lemma}
\begin{proof}
Take independent standard Gaussian vectors $g,g'$ in the two ambient
spaces. The variables $X_i=\langle g,a_i\rangle$
and $Y_i=\langle g',b_i\rangle$ satisfy
$\mathbb E(X_i-X_j)^2\le\mathbb E(Y_i-Y_j)^2$.
For $a>0$, the smooth maximum
$f_a(z)=a^{-1}\ln\sum_i\exp(az_i)$ lies between
$\max_i z_i$ and $\max_i z_i+(\ln m)/a$, where $\ln$ is the
natural logarithm.
For a smooth function $F$, Gaussian integration by parts reads
$\mathbb E[g_iF(g)]=\mathbb E[\partial_iF(g)]$.
Applying it to $Z_t=\sqrt{1-t}X+\sqrt tY$ gives
\[
 \frac{d}{dt}\mathbb E f_a(Z_t)
 =\frac a4\sum_{i,j}\mathbb E(p_i p_j)
 \bigl(\mathbb E(Y_i-Y_j)^2-\mathbb E(X_i-X_j)^2\bigr)\ge0,
\]
where $p_i=e^{a(Z_t)_i}/\sum_j e^{a(Z_t)_j}$.
Integrate from zero to one and let $a\to\infty$.
Equation~\eqref{eq:mean-width-definition} gives the assertion.
\end{proof}

\subsection*{The contribution of the retained origin}
The auxiliary position remains the origin of every comparison. Retaining
it can improve the half-perimeter bound for the three tips.

\Needspace{11\baselineskip}
\begin{lemma}[An additional mean-width bound]\label{lem:basic-apex-gain}
Let $K=\conv\{x_1,x_2,x_3\}\subset\mathbb R^3$ be a nondegenerate
triangle of perimeter $P$. Let $d$ be the distance from the origin
to its affine plane, and suppose $0\le l\le d$ and $P\le P_+$.
Then
\begin{equation}\label{eq:basic-apex-gain}
 W(\{0,x_1,x_2,x_3\})
 \ge\frac P2+\frac{5l^3}{3\bigl(5(P_+/(2\pi))^2+3l^2\bigr)}
 \ge\frac P2+\frac{l^3}{3\bigl((P_+/(2\pi))^2+l^2\bigr)}.
\end{equation}
When $l=0$, the second term is interpreted as zero. For a degenerate
triangle, the lower bound $W(\{0,x_1,x_2,x_3\})\ge P/2$ is used.
\end{lemma}
\begin{proof}
Assume $l>0$; the zero and degenerate cases follow from monotonicity
of mean width. Let $c$ be the perpendicular projection of the origin to the plane
of $K$. For a unit vector $u$ parallel to that plane, put
$\rho(u)=\max_i\langle x_i-c,u\rangle$. This is the support
function of the triangle relative to $c$. Its circle average is
$v=P/(2\pi)$. The function $\rho$ may be negative when $c$ lies
outside the triangle; the calculation below allows this.

Integrating the added support in the perpendicular direction in the
spherical formula for mean width gives
\begin{equation}\label{eq:origin-support-integral}
 W(\{0,x_1,x_2,x_3\})-\frac P2=\mathbb E J_d(\rho),
 \qquad J_d(s)=d-s\operatorname{atan2}(d,s).
\end{equation}
Here the expectation is the uniform circle average, and
$\operatorname{atan2}(d,s)\in(0,\pi)$ has sine
$d/\sqrt{d^2+s^2}$ and cosine $s/\sqrt{d^2+s^2}$.
Measure the polar angle $\theta$ from the perpendicular direction
pointing from $c$ towards the origin. At a fixed planar direction
the added support is the
positive part of $d\cos\theta-t\sin\theta$; its integral against
$\sin\theta\,d\theta$ is $J_d(t)/2$, and the normalization of
mean width gives the displayed identity.

For $d>0$,
\begin{equation}\label{eq:origin-gain-derivatives}
 \frac{\partial J_d(s)}{\partial d}=\frac{d^2}{d^2+s^2}\ge0,
 \qquad J_d''(s)=\frac{2d^3}{(d^2+s^2)^2}>0.
\end{equation}
We may therefore replace $d$ by $l$ and apply convexity to the
circle average. Since $v>0$, this gives
\[
 \mathbb E J_d(\rho)\ge J_l(v)
 =\int_0^l\frac{t^2}{v^2+t^2}\,dt
 \ge\frac{5l^3}{3(5v^2+3l^2)}.
\]
For the last step, apply convexity of $x\mapsto1/x$ to the
probability density $3t^2/l^3$ on $[0,l]$. The mean of $t^2$
under this density is $3l^2/5$. Now use $v\le P_+/(2\pi)$;
the second inequality in the statement is immediate.
\end{proof}


\section{Allowing the other two radii to vary}\label{sec:profiled}

We strengthen the endpoint comparison by allowing the other two radii
to redistribute while keeping their sum fixed~\cite{Swarm1245}.
The resulting upper bound applies to a minimizing split. To contradict
it, Section~\ref{sec:gram-comparisons} will exclude every split,
including those with a zero radius.

Throughout this section, $F$ is the same diagonal function on the
three Fermat rays. Write
\[
 k_{ij}=-\cos\theta_{ij},\qquad \tfrac12\le k_{ij}<1.
\]
All three pairs must therefore be nonantipodal; other bounds handle
boxes reaching an antipodal pair.

\subsection*{The exact value on a two-ray face}

The face values and their affine lower bounds will supply regularity
at positive splits and control the zero-radius cases directly.

\begin{lemma}[Face values and an affine lower bound]
\label{lem:radial-face-anchor}
For $t,z\ge0$, after relabeling the surviving pair as $1,2$,
the value with the third radius zero is
\begin{equation}\label{eq:exact-two-ray-face}
 F(t,z,0)
 =\frac{t+z+\sqrt{t^2+z^2+2k_{12}tz}}2.
\end{equation}
For distinct indices $i,j,k$ and every nonnegative radius vector $r$,
\begin{equation}\label{eq:affine-face-anchor}
 F(r)\ge F(r\text{ with }r_i=0)+(1-k_{jk})r_i.
\end{equation}
\end{lemma}

\begin{proof}
For any three positions $a,b,c$ in a spectral space, one has
\begin{equation}\label{eq:triangle-diagonal-upper}
 2\delta(\{a,b,c\})\le d(a,b)+d(b,c)+d(c,a).
\end{equation}
To prove this, place a dimension-$n$ identity on each edge, with
indices $i,j,k$. The progression-free construction cited in
\cite[paragraph following Proposition~5.2]{OAIgeometry} gives
$B\subseteq\{1,\ldots,\lfloor n/3\rfloor\}$ of size $n^{1-o(1)}$
with no nonconstant three-term progression. Project the three local
coordinate pairs onto $j-i\in B$, $k-j\in B$, and
$k-i\in2B:=\{2b:b\in B\}$. The consecutive differences must
agree. Each surviving triple is determined by any local pair, so
these projections produce a diagonal of size at least
$\lfloor n/3\rfloor|B|=n^{2-o(1)}$: take $i\le\lfloor n/3\rfloor$
and the common difference in $B$. Taking logarithmic values and
dividing by $\log_2n$ proves~\eqref{eq:triangle-diagonal-upper}
over every coefficient field.

Apply Lemma~\ref{lem:regular-link-model} with the nonantipodal
pair $1,2$ as base and let the remaining radius tend to zero.
Its mean width is half the perimeter of the apex-tip triangle,
giving the reverse inequality. The tip distance is
$\sqrt{t^2+z^2+2k_{12}tz}$, so
\eqref{eq:exact-two-ray-face} follows, including zero radii by
continuity. For an antipodal surviving pair the apex lies on
the tip segment, giving the same formula directly by free insertion.

For \eqref{eq:affine-face-anchor}, use the midpoint comparison
on the opposite pair $j,k$. Put $q^2=(1-k_{jk})/2$ and
$s^2=1-q^2$. The two base directions are
$u_j=(q,s,0)$ and $u_k=(q,-s,0)$; the third unit direction
$v$ has first coordinate $f\le-2q$. Discarding the apex
from the Euclidean comparison gives half the perimeter of
the triangle with tips $r_iv,r_ju_j,r_ku_k$. The inequalities
\[
 |r_ju_j-r_iv|\ge r_j-r_i\langle u_j,v\rangle,
 \qquad
 |r_ku_k-r_iv|\ge r_k-r_i\langle u_k,v\rangle
\]
show that this half-perimeter is at least
\[
 \frac{r_j+r_k+|r_ju_j-r_ku_k|}{2}-qfr_i
 \ge F(r\text{ with }r_i=0)+(1-k_{jk})r_i.
\]
This proves the affine bound. Its conclusion for an antipodal
opposite pair is simply coordinatewise monotonicity.
\end{proof}

\subsection*{Minimizing over the split}

Relabel the chosen moving ray as the first ray and define
\begin{equation}\label{eq:profile-definition}
 g(t,z)=\min_{\substack{v,w\ge0\\v+w=z}}F(t,v,w),
 \qquad t,z>0.
\end{equation}
The minimum exists by compactness. Interpolating attaining triples
proves convexity; scaling them proves homogeneity. Monotonicity and
separate $1$-Lipschitz continuity also pass from $F$ to $g$.

\begin{lemma}[Regularity of the minimized diagonal function]
\label{lem:profile-regularity}
Fix $z>0$ and a positive interval of values of $t$. Suppose that,
at every point of the interval,
\begin{equation}\label{eq:profile-regularity-guard}
 t\ge z/2\qquad\text{or}\qquad g(t,z)>z.
\end{equation}
Then $g(\,\cdot\,,z)$ is $C^{1,1}$ locally on the interval and
\begin{equation}\label{eq:profile-curvature}
 g_{tt}(t,z)\le
 \frac{2(1-g_t(t,z))}{t}
 +\frac{2(1-g_t(t,z))^2}{g(t,z)-t}
\end{equation}
almost everywhere. The conclusion includes points at which a
minimizing split has a zero radius or is not unique. Moreover,
\begin{equation}\label{eq:profile-strict-gap}
 g(t,z)-t>z/2.
\end{equation}
\end{lemma}

\begin{proof}
We first prove the strict gap without a regularity assumption.
At any split, relabel the neighbors so that $v\ge w$, and put
$k=k_{12}<1$ for the pair formed by the moving ray and the
neighbor of radius $v$. The face value and affine bound give
\[
 F(t,v,w)\ge
 \frac{t+v+\sqrt{t^2+v^2+2ktv}}2+(1-k)w.
\]
Since the square root is at least $t+kv$,
\[
 F(t,v,w)-t-z/2
 \ge\frac{k(v-w)+(1-k)w}{2}>0.
\]
The last inequality also holds when $w=0$, since $v=z>0$.
Taking the minimum over the compact split interval proves
\eqref{eq:profile-strict-gap}.

At a positive attaining split, every subgradient $(p,\lambda)$
of $g$ pulls back under $(s,v',w')\mapsto(s,v'+w')$ to a
subgradient of $F$. Hence
\[
 (p,\lambda,\lambda)\in\partial F(t,v,w),\qquad
 0\le p,\lambda\le1,\qquad g=tp+z\lambda.
\]
Comparison with the affine face bounds gives
$p_i\ge1-k_{jk}>0$ for every component. With $d=1-p\in[0,1]$,
Euler's identity becomes
\begin{equation}\label{eq:profile-gradient-sum}
 z(p+2\lambda-2)
 =2(g-t)-z+(2t-z)d.
\end{equation}
The right side is positive when $t\ge z/2$, and is at least
$2(g-z)>0$ under the other guard. Lemma~\ref{lem:radial-regularity}
makes $F$ locally $C^{1,1}$ there. Its unique gradient then makes
the subgradient of $g$ unique as well.

At a boundary split, $g$ has a smooth upper contact with
\eqref{eq:exact-two-ray-face}, again forcing a unique subgradient.
Thus $g$ is differentiable throughout the guarded region, which
is locally open: at $t=z/2$ the strict gap implies $g>z$.
Convexity makes its gradient continuous.

For the curvature bound, we must also handle optimizer sets of
three-dimensional measure zero. A \emph{smooth lower test} is a twice continuously
differentiable function that agrees at the point of contact and
lies below the function in a neighborhood.
Lemma~\ref{lem:inverse-lower-test} transfers the inverse-matrix
inequality to such tests at every positive attaining split.
If $\varphi$ touches $g(\,\cdot\,,z)$ from below at $t$,
homogeneity gives the lower test
\[
 \psi(s,v',w')=
 \frac{v'+w'}{z}\,
 \varphi\!\left(\frac{zs}{v'+w'}\right).
\]
Its weighted Hessian at $(t,v,w)$, meaning
$\tfrac12D_{(t,v,w)}(\nabla^2\psi)D_{(t,v,w)}$, equals
$\gamma aa^{\mathsf T}$, where
\[
 \gamma=\tfrac12t^2\varphi''(t),\qquad
 a=(1,-v/z,-w/z).
\]
The test matrix is
$\operatorname{diag}(tp,v\lambda,w\lambda)+\gamma aa^{\mathsf T}$.
For $\gamma>0$ it is positive definite, and the rank-one inverse
formula, using
$(v/z)^2/(v\lambda)+(w/z)^2/(w\lambda)=1/(z\lambda)$, gives
\begin{equation}\label{eq:profile-Schur}
 tp+\frac{\gamma z\lambda}{\gamma+z\lambda}\le t.
\end{equation}
Writing $u=1-p$ and $K=g-t$, one has $z\lambda=K+tu$.
Equation~\eqref{eq:profile-Schur} becomes
$\gamma K\le tu(K+tu)$, which is
\eqref{eq:profile-curvature} with $\varphi''$ in place of
$g_{tt}$. For $\gamma\le0$ this upper bound is automatic.
At a boundary split, differentiating the exact face function
gives the same bound. Appendix~\ref{app:profile-regularity}
proves this calculation and the final step: $g(\,\cdot\,,z)$ is
\emph{semiconcave}, meaning that locally $g(t,z)-Ct^2$ is concave
for some constant $C$. Together with convexity, this gives
$C^{1,1}$ regularity and~\eqref{eq:profile-curvature} almost everywhere.
\end{proof}

\subsection*{A rational upper bound at any guarded endpoint}

The following calculus lemma also applies to the fixed-neighbor
comparison in Section~\ref{sec:rotated-comparison}.

\begin{lemma}[Reciprocal gap]\label{lem:reciprocal-gap}
Let $f$ be $C^{1,1}$ on a positive interval, with $0\le f'\le1$.
For a \emph{fixed} constant $c$, put $K(t)=f(t)-t-c>0$ and
$u(t)=1-f'(t)$. If
\[
 f''(t)\le\frac{2u(t)}t+\frac{2u(t)^2}{K(t)}
 \quad\text{almost everywhere},
\]
then $t^2u(t)/K(t)^2$ is nondecreasing and $y\mapsto1/K(1/y)$
is convex. In particular, for any $a,t$ in the interval,
\begin{equation}\label{eq:reciprocal-gap-tangent}
 \frac1{K(t)}\ge\frac1{K(a)}+
 \frac{a^2u(a)}{K(a)^2}\left(\frac1a-\frac1t\right).
\end{equation}
\end{lemma}
\begin{proof}
Since $K'=-u$ and $u'=-f''$, differentiation gives
$(t^2u/K^2)'\ge0$ almost everywhere. These functions are locally
absolutely continuous, so the monotonicity holds everywhere.
The derivative of $1/K(1/y)$ at $y=1/t$ is $-t^2u(t)/K(t)^2$,
which is nondecreasing in $y$. Its tangent inequality is
\eqref{eq:reciprocal-gap-tangent}.
\end{proof}

Let $r$ be a positive minimum of $F$ on the simplex
$r_1+r_2+r_3=1$, and write $h=F(r)$. By
Proposition~\ref{prop:radial-minimizer}, $F_i(r)=h$.
For the selected radius $r_1$, rescale the sum of the other
two radii to one, and put
\begin{equation}\label{eq:profile-initial-data}
 x=\frac{r_1}{1-r_1},
 \qquad
 g(x,1)=h(1+x),\qquad g_t(x,1)=h.
\end{equation}
Indeed global minimality and homogeneity give
$F(s,v,w)\ge h(s+v+w)$ for every nonnegative triple.
The rescaled original split attains equality at $(x,1)$.
Every subgradient of $g$ there pulls back to a subgradient of $F$
at this positive triple. Its gradient is $(h,h,h)$ by
Proposition~\ref{prop:radial-minimizer} and homogeneity.
Thus the subgradient of $g$ is uniquely $(h,h)$, proving the
displayed derivative without any further regularity guard.

\begin{proposition}[Profiled endpoint bound]\label{prop:profile-cap}
Suppose an already proved uniform bound supplies
$F(r)\ge h_0\sum_i r_i$, with $0<h_0\le h\le h_*<1$.
Fix $t>0$ and assume
\begin{equation}\label{eq:profile-automatic-guard}
 \min(x,t)\ge\tfrac12
 \quad\text{or}\quad
 h_0(1+\min(x,t))>1.
\end{equation}
If $h-(1-h)x^2/t>0$, then
\begin{equation}\label{eq:profile-rational-cap}
 g(t,1)\le\mathcal U(x,t,h)
 :=t+\frac{[h-(1-h)x]^2}{h-(1-h)x^2/t}.
\end{equation}
The endpoint $t$ may lie on either side of $x$.
\end{proposition}

\begin{proof}
The automatic guard licenses Lemma~\ref{lem:profile-regularity}
throughout the interval from $x$ to $t$. Apply
Lemma~\ref{lem:reciprocal-gap} to $f(s)=g(s,1)$ with $c=0$.
Here $K(x)=h-(1-h)x=:B>0$ and $u(x)=1-h$, so
\eqref{eq:reciprocal-gap-tangent} gives
\[
 \frac1{K(t)}\ge
 \frac1B-\frac{x^2(1-h)}{B^2}
                 \left(\frac1t-\frac1x\right)
 =\frac{h-(1-h)x^2/t}{B^2}.
\]
Inverting its positive right side proves~\eqref{eq:profile-rational-cap}.
\end{proof}

\begin{corollary}[Four-corner upper bound]
\label{cor:profile-four-corners}
Suppose $x\in[x_-,x_+]$ and $h\in[h_0,h_*]\subset(0,1)$.
For a fixed $t>0$, assume
\[
 h_0-(1-h_0)x_+>0,\qquad
 h_0-(1-h_0)x_+^2/t>0,
\]
and assume~\eqref{eq:profile-automatic-guard} with $x_-$
in place of $x$. Then
\begin{equation}\label{eq:profile-four-corner-cap}
 g(t,1)\le
 \max_{\substack{\xi\in\{x_-,x_+\}\\
                  \eta\in\{h_0,h_*\}}}
                 \mathcal U(\xi,t,\eta).
\end{equation}
Every expression on the right is rational when its arguments
are rational.
\end{corollary}

\begin{proof}
The two positivity conditions hold throughout the parameter
rectangle because their left sides increase with $h$ and
decrease with $x$. For fixed $x$, the fraction in
\eqref{eq:profile-rational-cap} is a square of an affine
function of $h$ divided by a positive affine function of $h$.
Such a function is convex, so its maximum on an interval is
at an endpoint. For fixed $h$, direct differentiation gives
\[
 \frac{\partial\mathcal U}{\partial x}
 =\frac{2h(1-h)[h-(1-h)x](x/t-1)}
        {[h-(1-h)x^2/t]^2}.
\]
Thus $\mathcal U$ decreases up to $x=t$ and increases after
it; its maximum on the $x$ interval is also at an endpoint.
These two observations prove~\eqref{eq:profile-four-corner-cap}.
\end{proof}

The endpoint bound concerns $g(t,1)$, not the original split
$F(t,v,w)$. It asserts that at least one split has a small
value. This distinction is why the subsequent lower bounds
must exclude the entire closed split interval.

\section{Outward comparisons with consistent angular parameters}
\label{sec:rotated-comparison}

Let $r$ be the positive simplex minimum, with $F(r)=F_i(r)=h$.
We give a fixed-neighbor counterpart to the profiled comparison,
then construct Euclidean lower bounds keeping the angular parameters
together~\cite{Swarm11969}. Throughout, $h\le h_*<1$ is the
candidate inequality to exclude.

\subsection*{An outward endpoint inequality}

\begin{lemma}\label{lem:outward-endpoint}
Relabel the radii as $(a,b,c)$, and suppose
\[
 a+b+c=1,\qquad F(a,b,c)=h\le h_*<1,
 \qquad F_1(a,b,c)=F_2(a,b,c)=F_3(a,b,c)=h.
\]
Let $h_0\le h$ be a known lower bound. Fix $T\ge0$, and write
$R=a+T$ and $m=\max\{b,c\}$. Suppose that
$W_{\rm end}\le F(R,b,c)$ and that
\begin{equation}\label{eq:outward-deletion-conditions}
 W_{\rm end}>R+m,\qquad
 \max\{W_{\rm end}-T,h_0\}>b+c.
\end{equation}
Set
\[
 C=W_{\rm end}-R-h_*m>0,\qquad
 \Delta=h_*+T-W_{\rm end}.
\]
Then $\Delta\ge0$ and
\begin{equation}\label{eq:outward-endpoint-obstruction}
 \Delta(C+\Delta)\ge C(1-h_*)\frac{aT}{a+T}.
\end{equation}
Without the conditions in \eqref{eq:outward-deletion-conditions},
the inequality $\Delta<0$ already excludes $h\le h_*$.
\end{lemma}

\begin{proof}
The Lipschitz bound gives $W_{\rm end}\le h+T\le h_*+T$,
so $\Delta\ge0$ without any regularity premise. Under the guards,
put $f(t)=F(t,b,c)$ for $a\le t\le R$. Monotonicity and
the radial Lipschitz bound give
\[
 f(t)\ge W_{\rm end}-(R-t)>t+m,
 \qquad
 f(t)\ge\max\{W_{\rm end}-T,h_0\}>b+c.
\]
Thus $F$ exceeds every two-radius sum throughout the segment,
and Lemma~\ref{lem:radial-regularity} applies there.

Submodularity bounds the two fixed-coordinate derivatives by
their initial value $h\le h_*$. Put
\[
 u(t)=1-f'(t),\qquad K(t)=f(t)-t-h_*m.
\]
Then $K(t)\ge K(R)\ge C>0$, and Euler's identity gives
\[
 g_j(t)\ge K(t)+t u(t),
\]
for either fixed coordinate. For example,
$bF_2=f-tf'-cF_3\ge f-t+tu-h_*c\ge K+tu$.
Lemma~\ref{lem:grounded-curvature}, with $B=K+tu$, supplies
the curvature hypothesis of Lemma~\ref{lem:reciprocal-gap}.
Apply its tangent inequality with the fixed offset $h_*m$ and
$u(a)=1-h\ge1-h_*$:
\[
 \frac1{K(R)}-\frac1{K(a)}
 \ge \frac{(1-h_*)aT}{R K(a)^2}.
\]
For $J=K(a)-K(R)=h+T-f(R)$, one has $0\le J\le\Delta$,
and the last display is equivalent to
\[
 J+\frac{J^2}{K(R)}\ge(1-h_*)\frac{aT}{R}.
\]
Now use $K(R)\ge C$ and $J\le\Delta$ to obtain
\eqref{eq:outward-endpoint-obstruction}.
\end{proof}

The endpoint has total radius $1+T$; $F$ keeps its original scale.

\subsection*{Choosing one position on a base arc}

Choose an ordered pair of directions $e_j,e_k$ with
angle $\theta=\theta_{jk}<\pi$, and let $i$ be the remaining index.
Put
\begin{equation}\label{eq:rotated-base-parameters}
 q=\cos(\theta/2)>0,\qquad s=\sin(\theta/2)>0,
 \qquad w=w_{jk}=\frac12-2q^2.
\end{equation}
The base directions have coordinates $(q,-s,0)$ and $(q,s,0)$.
Choose a number $\kappa>0$ and define
\begin{equation}\label{eq:chosen-arc-position}
 X_\kappa=\frac{s}{q}\frac{\kappa-1}{\kappa+1},
 \qquad t=\frac\theta2-\arctan X_\kappa.
\end{equation}
Since $|X_\kappa|<\tan(\theta/2)$, this selects an interior
point of the base arc.

At this point, rotate the model of
Lemma~\ref{lem:regular-link-model} so that its base has the fixed
coordinates above. Write its third unit vector as
$(\xi,Y,Z)$, where $Z\ge0$. The stationarity inequality in
that lemma becomes
\begin{equation}\label{eq:rotated-stationarity}
 \xi\le-2q+X_\kappa Y.
\end{equation}
Indeed, if $f(t)$ is the first coordinate before rotation and
$d=t-\theta/2$, then
$\xi+\tan(d)Y=f(t)/\cos d\le-2q$.
At a nonregular parameter use the limiting model from that lemma.
Fix its unit vectors before varying the radii: the comparison
then bounds the same $F(\rho)$ at every positive $\rho$.

There are two alternatives for the sign of $Y$. If $Y\ge0$, set
$a=j$, $b=k$ and $\lambda=\kappa$. If $Y<0$, reflect the
second coordinate and set $a=k$, $b=j$ and $\lambda=1/\kappa$.
In either case write $y=|Y|$; the base endpoint indexed by $a$
now has second coordinate $-s$.
The identity $X_{1/\kappa}=-X_\kappa$ shows that these alternatives
describe the same chosen position on the arc.

Put $v=w_{ia}$. The fact that the comparison does not increase
the distance between directions $i,a$ gives
\[
 q\xi-sy\ge-\frac12-v.
\]
Together with \eqref{eq:rotated-stationarity}, in the chosen
orientation, this implies
\[
 0\le y\le\frac{w+v}{s-qX_\lambda}
            =\frac{(\lambda+1)(w+v)}{2s}.
\]
We can therefore write
\begin{equation}\label{eq:normalized-angular-loss}
 y=\frac{(\lambda+1)z(w+v)}{2s},\qquad 0\le z\le1.
\end{equation}
If $w+v=0$, then $y=0$, and we take $z=0$.
Define also
\begin{equation}\label{eq:raised-first-coordinate}
 f=-2q+\frac{(\lambda-1)z(w+v)}{2q}.
\end{equation}
The actual third direction has $\xi\le f$.

\Needspace{13\baselineskip}
\begin{lemma}[The three comparison coefficients]
\label{lem:rotated-coefficients}
For the sign and parameter $z$ just defined, set
\begin{equation}\label{eq:correlated-angular-coefficients}
 c_{ab}=\frac12+w,\qquad
 c_{ia}=\frac12-w+z(w+v),\qquad
 c_{ib}=\frac12-w-\lambda z(w+v).
\end{equation}
At every positive radius vector $\rho$, the squared side lengths
of the actual Euclidean comparison are at least
\begin{equation}\label{eq:rotated-side-lower}
 \rho_\ell^2+\rho_m^2+2c_{\ell m}\rho_\ell\rho_m
 \qquad(\ell<m).
\end{equation}
If $f\le0$, there is also a Euclidean comparison with third
unit vector
\begin{equation}\label{eq:saturated-rotated-vector}
 (f,y,\sqrt{1-f^2-y^2}),
\end{equation}
whose squared side lengths equal
\eqref{eq:rotated-side-lower}. Its mean width, including the
origin, is at most $F(\rho)$.
\end{lemma}

\begin{proof}
The negative dot products of the third direction with the two
base directions are at least $-qf+sy$ and $-qf-sy$.
Substitution of \eqref{eq:normalized-angular-loss} and
\eqref{eq:raised-first-coordinate} gives the last two
coefficients in \eqref{eq:correlated-angular-coefficients}.
The first is the negative dot product of the base directions.
The cosine law proves the side-length assertion.

If $\xi\le f\le0$, then $f^2+y^2\le\xi^2+y^2\le1$,
so \eqref{eq:saturated-rotated-vector} is real. Replacing
$\xi$ by $f$ decreases the two moving side lengths and
preserves the distances to the origin. Gaussian comparison,
Lemma~\ref{lem:gaussian-comparison}, proves the mean-width bound.
The side-length assertion itself does not require $f\le0$.
\end{proof}

We call~\eqref{eq:saturated-rotated-vector} the \emph{saturated model}:
its first coordinate equals the upper bound $f$ for the original
coordinate $\xi\le f$.

\subsection*{Keeping the angular coefficients together}

We will enclose $w,v$ in closed intervals
$[w_-,w_+],[v_-,v_+]\subseteq[0,1/2]$, with $w_+<1/2$,
and enclose $z$ in a closed subinterval $[z_-,z_+]$ of $[0,1]$.
For fixed radii define
\begin{equation}\label{eq:angular-half-perimeter}
 P_\lambda(\rho;w,v,z)
 =\frac12\sum_{\ell<m}
 \sqrt{\rho_\ell^2+\rho_m^2+
                         2c_{\ell m}(w,v,z)\rho_\ell\rho_m}.
\end{equation}
At the parameters of the actual comparison, whenever the radicals
are real, Lemma~\ref{lem:rotated-coefficients}
and the half-perimeter formula for a triangle give
$F(\rho)\ge P_\lambda(\rho;w,v,z)$.

\begin{lemma}[Consistent angular corners]
\label{lem:consistent-angular-corners}
Suppose the three coefficients in
\eqref{eq:correlated-angular-coefficients} are at least $-1$
at each of the eight triples
\[
 (w,v,z)\in\{w_-,w_+\}\times
                    \{v_-,v_+\}\times\{z_-,z_+\}.
\]
Then, for every fixed positive $\rho$,
\begin{equation}\label{eq:consistent-angular-minimum}
 P_\lambda(\rho;w,v,z)
 \ge \min_{\substack{w'\in\{w_-,w_+\}\,,\ v'\in\{v_-,v_+\}\\
                         z'\in\{z_-,z_+\}}}
                    P_\lambda(\rho;w',v',z').
\end{equation}
\end{lemma}

\begin{proof}
For fixed $z$, each radicand is affine in the pair $(w,v)$.
For fixed $w,v$, it is affine in $z$. The corner assumptions
therefore ensure nonnegative radicands throughout the box.
Concavity of the square root shows first that the minimum
over $(w,v)$ is bounded below by the minimum at the four
corners of that rectangle, and then that the minimum on each
$z$ interval is bounded below by its two endpoint values.
This proves \eqref{eq:consistent-angular-minimum}.
\end{proof}

Both occurrences of $w$ and of $v$ use the same values in each
corner. This retains the relation between the two moving sides.
All three coefficients are at most one on the enclosing box.
The enclosing rectangle need not consist entirely of realizable
angles. If a corner coefficient is below $-1$, we use the
lower bound zero for the entire half-perimeter on that interval.
This convention is valid without applying the corner lemma.

\subsection*{Lower bounds over a radius interval}

The radii at an outward endpoint vary in a set of the form
\begin{equation}\label{eq:radius-slice}
 \mathcal R_S=
 \left\{\rho:\rho_j^-\le\rho_j\le\rho_j^+\ (j=1,2,3),
                  \ \rho_1+\rho_2+\rho_3=S\right\},
 \qquad S>0.
\end{equation}
The superscripts $-$ and $+$ denote lower and upper bounds.
At an outward endpoint, $S=1+T$. For each of the eight angular
corners we lower-bound \eqref{eq:angular-half-perimeter}
on this same set.

Here is the supporting linear bound used for that purpose.
The angular coefficients in the preceding valid corners are also
at most one, by \eqref{eq:correlated-angular-coefficients}.
For $-1\le c\le1$, put
\[
 N_c(x,y)=\sqrt{x^2+y^2+2cxy}.
\]
It is a norm, or a seminorm when $c=\pm1$, because its defining
quadratic form is positive semidefinite. At a reference point
$(x_0,y_0)$ with $N_c(x_0,y_0)>0$, convexity and homogeneity give
\begin{equation}\label{eq:radial-norm-support}
 N_c(x,y)\ge
 \frac{(x_0+cy_0)x+(y_0+cx_0)y}{N_c(x_0,y_0)}.
\end{equation}
If the denominator is zero, the zero linear function is used.
Adding the three supporting functions and dividing by two gives
a linear lower bound for the half-perimeter. To minimize it on
$\mathcal R_S$, start with every radius at its lower bound and
distribute the remaining total in increasing order of the three
linear coefficients, stopping at each upper bound. An exchange
of mass from a larger coefficient to a smaller one can only
decrease the value, which proves this rule.

An independent lower bound comes from the three radicals directly.
For example, replace $x^2,y^2$ by their lower interval endpoints;
in $2cxy$, use the lower product when $c\ge0$ and the upper
product when $c<0$. Replace a negative resulting radicand by zero.
Take the larger of this bound and the supporting linear bound
at each angular corner, and then the smallest value over the
eight corners. Denote the result by $P_*$. The preceding lemma
gives $F(\rho)\ge P_*$ uniformly on the chosen angular and
radius intervals.

\subsection*{Adding the contribution of the origin}

When $f\le0$ throughout the angular interval, we can use the
real model \eqref{eq:saturated-rotated-vector}. Let $K$ be
the triangle formed by its three scaled tips. Its perimeter
satisfies $P(K)\le2S$, since each side is at most the sum of
its endpoint radii. Suppose $d_*$ is a uniform lower bound
for the distance from the origin to the affine plane of $K$.
Lemma~\ref{lem:basic-apex-gain} then supplies
\begin{equation}\label{eq:uniform-retained-origin-gain}
 G_* = \frac{d_*^3}{3((S/\pi)^2+d_*^2)},\qquad
 F(\rho)\ge P_*+G_*.
\end{equation}
The gain is computed on the full angular interval and is added
after the minimum over corners. If the sign condition or a
positive plane-distance bound is unavailable, take $G_*=0$.

The general plane-distance estimates are proved in
Appendix~\ref{app:auxiliary}. In the present notation, let
$d_{ab}$ be the base length and put
\[
 b_0=\frac{2\rho_a\rho_bqs}{d_{ab}},\qquad
 \nu=\frac{(s(\rho_a+\rho_b),q(\rho_a-\rho_b))}{d_{ab}}.
\]
Here $b_0$ is the distance to the base line and $\nu$ the unit
normal pointing from the origin towards it. Given $|f|\le f_+$
and $y\le y_+$, put
$Z_-=\sqrt{\max\{0,1-f_+^2-y_+^2\}}$ and choose
$J_+\ge f_++y_+|\nu_2|$. Equation~\eqref{eq:scalar-line-distance}
gives the lower bound
\begin{equation}\label{eq:rotated-plane-distance}
 \frac{b_0\rho_i Z_-}
 {\sqrt{(b_0+\rho_i J_+)^2+(\rho_i Z_-)^2}}.
\end{equation}
Use lower bounds for $b_0,\rho_i,Z_-$ and an upper bound for $J_+$.
The appendix also gives $3\sqrt3D_-/(2S^2)$ when
$D_-$ bounds $2\rho_a\rho_b\rho_iqsZ$ from below. Each estimate
defaults to zero if a required positive input is unavailable;
take their maximum. No degenerate area is divided out.

\subsection*{Excluding a closed parameter box}

We finally state how the comparisons are used uniformly.
Let $\mathcal R_1$ be a nonempty radius set of the form
\eqref{eq:radius-slice}, with total one and positive lower radii.
Fix an extended coordinate $i$ and $T\ge0$. Suppose the preceding
construction gives a lower bound $W_{\rm end}$ for
$F(r_1,\ldots,r_i+T,\ldots,r_3)$ on the entire parameter box
and the chosen sign and $z$ interval.
For $0\le\gamma\le1$, define
\[
 M_\gamma=\max_{r\in\mathcal R_1}
       \bigl(r_i+\gamma\max\{r_j,r_k\}\bigr),\qquad
 N=\max_{r\in\mathcal R_1}(r_j+r_k),
\]
where $j,k$ are the other two indices. These are maxima of
linear functions on the intersection of a box with a simplex,
so they can be evaluated by the allocation rule above, in
decreasing coefficient order.
Let $a_-=r_i^-$ and set
\[
 C_-=W_{\rm end}-T-M_{h_*},\qquad
 \Delta=h_*+T-W_{\rm end}.
\]
If $\Delta<0$, the box is excluded by the Lipschitz bound.
Otherwise the conditions
\begin{equation}\label{eq:uniform-endpoint-conditions}
 W_{\rm end}>T+M_1,\qquad
 \max\{W_{\rm end}-T,h_0\}>N,\qquad C_->0
\end{equation}
make Lemma~\ref{lem:outward-endpoint} applicable at every
stationary vector in the box. Its necessary inequality implies
\begin{equation}\label{eq:uniform-endpoint-obstruction}
 \Delta(C_-+\Delta)(a_-+T)
       \ge C_-(1-h_*)a_-T.
\end{equation}
Indeed, $C\ge C_-$ and $a/(a+T)\ge a_-/(a_-+T)$ in
\eqref{eq:outward-endpoint-obstruction}. A strict reverse
inequality in \eqref{eq:uniform-endpoint-obstruction} therefore
excludes all stationary vectors in the box.

For a fixed base and $\kappa$, certify both signs
($\lambda=\kappa,1/\kappa$) on closed loss intervals covering
$[0,1]$. The moving coordinate and $T$ may vary between intervals,
since the same fixed model bounds $F$ at every radius vector.
The actual configuration has one of these signs and loss values,
so one certified inequality excludes it. This is the complete
comparison formalized in Proposition~\ref{prop:complete-common-return}.

\section{Euclidean comparisons using the full Gram matrix}
\label{sec:gram-comparisons}

We now bound $F$ from below for every neighboring split allowed by the
profiled endpoint estimate. Keeping the three directions together leads
to four consistent Gram matrices and four supporting linear forms,
as used in the completed certificate~\cite{Swarm1245}.

\subsection*{From angular parameters to four matrices}

Retain the ordered base $a,b$, opposite index $i$, ratio $\lambda>0$,
and parameters $w,v,z$ from Lemma~\ref{lem:rotated-coefficients}.
Put $\zeta=z(w+v)$. The \emph{Gram matrix} of unit vectors is the matrix
of their pairwise inner products. In the order $(a,b,i)$, the saturated
comparison has
\begin{equation}\label{eq:full-gram-matrix}
 G(w,\zeta)=
 \begin{pmatrix}
 1&-\tfrac12-w&-\tfrac12+w-\zeta\\
 -\tfrac12-w&1&-\tfrac12+w+\lambda\zeta\\
 -\tfrac12+w-\zeta&-\tfrac12+w+\lambda\zeta&1
 \end{pmatrix}.
\end{equation}
Conversely, every positive semidefinite matrix is a Gram matrix:
diagonalize it and take square roots of its eigenvalues.

Suppose the three parameters lie in the closed intervals
\[
 w\in[w_-,w_+],\qquad v\in[v_-,v_+],\qquad
 z\in[z_-,z_+],
\]
where $0\le w_-\le w_+<1/2$, $0\le v_-\le v_+\le1/2$,
and $0\le z_-\le z_+\le1$.
The possible pairs $(w,\zeta)$ lie in the polygon
\begin{equation}\label{eq:gram-angular-polygon}
 \mathcal P=
 \left\{(w,\zeta):
 \begin{array}{l}
 w_-\le w\le w_+,\\
 z_-(w+v_-)\le\zeta\le z_+(w+v_+)
 \end{array}\right\}.
\end{equation}
This polygon is the convex hull of the four points obtained
by taking $w=w_-$ or $w_+$ and then taking either displayed
endpoint for $\zeta$. Some of the points may coincide.

\begin{lemma}[Four consistent Gram matrices]\label{lem:gram-polygon}
Assume that the saturation condition $f\le0$ from
Lemma~\ref{lem:rotated-coefficients} holds throughout the parameter
intervals, and that the four corner Gram matrices $G^{(1)},\ldots,G^{(4)}$
are positive definite. Then the saturated Euclidean comparison
of Lemma~\ref{lem:rotated-coefficients} has Gram matrix
\[
 G=\sum_{\nu=1}^4\mu_\nu G^{(\nu)},\qquad
 \mu_\nu\ge0,\qquad \sum_{\nu=1}^4\mu_\nu=1,
\]
and for every nonnegative radius vector $\rho$,
\[
 F(\rho)\ge
 W(\{0,\rho_a u_a,\rho_b u_b,\rho_i u_i\}),
 \qquad
 \langle u_\ell,u_m\rangle=G_{\ell m}.
\]
The coefficients $\mu_\nu$ depend only on the actual angular
parameters, not on $\rho$.
\end{lemma}

\begin{proof}
The matrix~\eqref{eq:full-gram-matrix} is affine in $(w,\zeta)$.
Express the actual point
of that polygon as a convex combination of its vertices.
Positive definiteness is preserved by this combination.
Lemma~\ref{lem:rotated-coefficients} supplies the Euclidean
comparison and its mean-width bound, simultaneously for all
positive radii. Continuity includes zero radii.
\end{proof}

The saturation check has a simple sufficient form. It is automatic
when $\lambda\le1$. When $\lambda>1$, it follows from
\[
 1-2w_+-(\lambda-1)z_+(w_++v_+)\ge0.
\]
Indeed $2qf=-1+2w+(\lambda-1)\zeta$ in the notation of
Section~\ref{sec:rotated-comparison}. The finite verification
checks the matrix conditions as exact inequalities. A failed
check leaves this comparison unavailable.

\subsection*{Fixing a Gaussian partition}

Write $Z$ for a standard Gaussian vector in $\mathbb R^3$.
A \emph{Gaussian partition} here means four disjoint measurable
sets $A_0,A_a,A_b,A_i$ whose union is $\mathbb R^3$ up to a set
of Gaussian measure zero. Define their first-moment vectors by
\[
 m_j=\sqrt{2\pi}\,\mathbb E[Z\,\mathbf1_{A_j}]
 \qquad(j=a,b,i),
\]
where $\mathbf1_A$ is one on $A$ and zero outside it. Put these
three vectors into the columns of a matrix $M$.

For a matrix, $\operatorname{tr}$ denotes the sum of its diagonal
entries. The square root of a positive semidefinite matrix is its
unique positive semidefinite square root, obtained by taking square
roots of its eigenvalues.

\begin{proposition}[Supporting forms from one Gaussian partition]
\label{prop:gram-partition}\label{cor:gram-four-planes}
Under the hypotheses of Lemma~\ref{lem:gram-polygon}, realize each
$G^{(\nu)}$ by unit vectors $u_j^{(\nu)}$. For one fixed Gaussian
partition with first moments $m_j$, put
$a_j^{(\nu)}=\langle u_j^{(\nu)},m_j\rangle$. Then
\begin{equation}\label{eq:gram-four-plane-bound}
 F(\rho)\ge\min_{1\le\nu\le4}\sum_j a_j^{(\nu)}\rho_j
 \qquad(\rho_j\ge0).
\end{equation}
Downward replacements of the coefficients preserve this bound.
\end{proposition}

\begin{proof}
Fix $\rho_j\ge0$. For any unit-vector Gram matrix $G=U^{\mathsf T}U$,
write $u_j$ for the columns of $U$ and
$D_\rho=\operatorname{diag}(\rho_a,\rho_b,\rho_i)$.
Assign each Gaussian vector in $A_j$ to its $j$th linear form in
\eqref{eq:mean-width-definition}, and $A_0$ to zero. The maximum is
at least the assigned value. Rotating the partition by an orthogonal
matrix $O$, meaning $O^{\mathsf T}O=I$, preserves Gaussian measure; hence
\[
 W(\{0,\rho_a u_a,\rho_b u_b,\rho_i u_i\})
 \ge\sum_j\rho_j\langle u_j,Om_j\rangle.
\]
Write $UD_\rho M^{\mathsf T}=V\operatorname{diag}(s_j)Q^{\mathsf T}$,
with $V,Q$ orthogonal and $s_j\ge0$ the singular values.
The maximum over $O$ is $\sum_j s_j$, attained at $O=VQ^{\mathsf T}$.
Thus
\begin{equation}\label{eq:partition-trace-bound}
 W(\{0,\rho_a u_a,\rho_b u_b,\rho_i u_i\})
 \ge \Psi_M(\rho,G):=
 \operatorname{tr}\sqrt{M D_\rho G D_\rho M^{\mathsf T}}.
\end{equation}

This lower bound is concave in $G$. Indeed, for positive semidefinite $B$,
\[
 \operatorname{tr}\sqrt B
 =\inf_{Y>0}\frac12\operatorname{tr}(Y+BY^{-1}),
\]
where $Y>0$ means real symmetric positive definite. The inequality is
$\|Y^{1/2}-Y^{-1/2}\sqrt B\|_{\rm F}^2\ge0$, with
$\|C\|_{\rm F}^2=\operatorname{tr}(C^{\mathsf T}C)$ the sum of squared
entries. Equality holds at $Y=\sqrt B$ when $B>0$ and follows by a
limit otherwise. An infimum of affine functions of $B$ is concave.

Apply this to the common combination $G=\sum_\nu\mu_\nu G^{(\nu)}$
from Lemma~\ref{lem:gram-polygon}. Using the identity rotation at each corner,
\[
 F(\rho)\ge\Psi_M(\rho,G)
 \ge\sum_\nu\mu_\nu\Psi_M(\rho,G^{(\nu)})
 \ge\sum_\nu\mu_\nu\sum_j a_j^{(\nu)}\rho_j
 \ge\min_\nu\sum_j a_j^{(\nu)}\rho_j.
\]
Nonnegative radii permit downward rounding of every coefficient.
\end{proof}

The same partition is used at all corners. Concavity belongs to
its lower bound $\Psi_M$; no concavity of mean width in the Gram
matrix is assumed.

\subsection*{Computing the first moments}

Choose a nondegenerate reference tetrahedron with vertices
$P_0=0,P_a,P_b,P_i$ in $\mathbb R^3$. For each $j$ let $A_j$
be the set of Gaussian vectors at which
$\langle Z,P_j\rangle$ is the largest of the four linear forms.
Ties have Gaussian measure zero. This gives a partition, and
differentiating the Gaussian maximum with respect to the three
coordinates of $P_j$ gives
\[
 m_j=\nabla_{P_j}W(\{0,P_a,P_b,P_i\}).
\]
The reference tetrahedron may be chosen freely; it is used
only to construct a lower bound.

For completeness, write $\ell_{jk}=|P_j-P_k|$.
The \emph{exterior dihedral angle} $\eta_{jk}$ is the angle
between the outward normals of the two faces meeting along
edge $jk$. The mean-width and gradient formulas are
\begin{align}
 W(\{P_0,P_a,P_b,P_i\})
 &=\frac1{2\pi}\sum_{j<k}\ell_{jk}\eta_{jk},
 \label{eq:dihedral-width}\\
 m_j&=\frac1{2\pi}\sum_{k\ne j}
             \eta_{jk}\frac{P_j-P_k}{|P_j-P_k|}.
 \label{eq:width-gradient}
\end{align}
The first follows by integrating the support function over
the unit sphere: along the boundary between the regions
exposing $P_j$ and $P_k$, the derivative jump is $\ell_{jk}$
and the boundary length is $\eta_{jk}$. Differentiation gives
the second, because the classical Euclidean Schl\"afli identity
$\sum_{j<k}\ell_{jk}\,d\eta_{jk}=0$
cancels the derivatives of the angles~\cite{SwarmGeometry}.
In particular,
\begin{equation}\label{eq:cartesian-support}
 W(\{0,Q_a,Q_b,Q_i\})\ge\sum_j\langle m_j,Q_j\rangle
\end{equation}
for arbitrary vectors $Q_j$. This also follows directly from
the fixed partition.

Reference vertices with rational coordinates permit directed
enclosures of every $m_j$. Integer square-root tests and
rational bounds for the dihedral angles then give the
downward coefficient bounds in
Proposition~\ref{cor:gram-four-planes}. Approximate calculations
may choose a useful reference, but the lower forms used in the
certificate are checked by exact inequalities.

\subsection*{Excluding every redistribution at an endpoint}

Choose a moving index $\ell\in\{a,b,i\}$ and an endpoint $t>0$.
Let $j,k$ be the other two indices. Normalize their total radius
to one and write
\[
 \rho_\ell=t,\qquad \rho_j=\tau,\qquad
 \rho_k=1-\tau,\qquad 0\le\tau\le1.
\]
Relabel the arguments in the definition of $g$ so that the
selected index $\ell$ is its first argument.
Suppose the profiled estimate of Section~\ref{sec:profiled}
gives $g(t,1)\le C$. By the definition of $g$, some minimizing
split $\tau$ therefore has $F(\rho(\tau))\le C$.
This same split must obey every valid lower bound for $F$.

\begin{proposition}[Finite exclusion of endpoint splits]
\label{prop:split-exclusion}
Suppose the following bounds are valid throughout one signed
angular interval:
\begin{enumerate}
 \item finitely many individual linear bounds $F(\rho)\ge L_s(\rho)$;
 \item finitely many families of four forms satisfying
 $F(\rho)\ge\min_\nu L_{m,\nu}(\rho)$.
\end{enumerate}
A minimizing split with $g(t,1)\le C$ must belong to
\begin{equation}\label{eq:split-feasible-set}
 [0,1]\ \cap\
 \bigcap_s\{\tau:L_s(\rho(\tau))\le C\}\ \cap\
 \bigcap_m\ \bigcup_{\nu=1}^4
          \{\tau:L_{m,\nu}(\rho(\tau))\le C\}.
\end{equation}
If this set is empty, the candidate stationary configuration
is excluded.
\end{proposition}

\begin{proof}
Every individual lower bound is at most the actual value.
For each four-form family, at least one of its forms must
be at most $C$. These are precisely the necessary conditions
in~\eqref{eq:split-feasible-set}. A minimizing split exists
because $F$ is continuous on the closed interval.
\end{proof}

All inequalities in~\eqref{eq:split-feasible-set} are linear
in $\tau$. With rational coefficients their intervals can be
computed exactly. The verifier starts with $[0,1]$, intersects
with an ordinary interval or a union of four intervals, and
may replace a surviving union by its smallest enclosing
interval. This replacement only enlarges the possible set.
An empty interval is therefore a valid exclusion, including
its boundary points. Several reference partitions can be
used in succession; each supplies another necessary condition
on the same possible split.

\subsection*{One comparison position for both signs}

Choosing a base and a ratio in
Section~\ref{sec:rotated-comparison} selects one position
on the base arc. We call this choice a \emph{common return}.
It has two sign alternatives, with reciprocal oriented ratios,
and in either case a loss parameter $z\in[0,1]$.
The position and ratio are fixed before considering these
alternatives.

\begin{proposition}[A complete common-return comparison]
\label{prop:complete-common-return}
Fix a base and a positive ratio for a box of original radii
and angular parameters. For each sign, cover $[0,1]$ by
finitely many closed loss intervals. Suppose that on each
interval a valid endpoint comparison excludes every candidate
in the box. The moving radius and endpoint may vary from one
interval to another. Then the whole box is excluded.
\end{proposition}

\begin{proof}
The actual Euclidean comparison at the chosen position has
one of the two signs and one loss value. That value belongs
to a closed interval in the corresponding cover. Its endpoint
comparison then contradicts the candidate configuration.
Changing the moving radius or endpoint does not change the
original radial invariant, the stationary minimum, or the
chosen position on the base arc.
\end{proof}

A subdivision of the original parameter box may give each
child its own complete common-return comparison, since both
children are retained.
A subdivision of a conditional loss interval must retain
its base, ratio, and sign, and must cover both subintervals.
These elementary distinctions ensure that each local
contradiction applies to the same candidate throughout its
proof. They will be used explicitly in the finite verification.

\section{The finite verification and the upper bound}
\label{sec:certificate}

We now assemble the proof. Set
\[
 \beta_*=\frac{10161}{8503},\qquad
 h_*=\frac{8503}{10161},\qquad h_0=\frac{200}{239}.
\]
The new target height is $h_*$; $h_0$ will come from a completed
earlier bound. By Proposition~\ref{prop:radial-minimizer}, a counterexample
would supply a positive radial minimum with
\begin{equation}\label{eq:new-stationary-witness}
 \sum_i r_i=1,\qquad
 h:=F(r)=\min_{\substack{s_i\ge0\\\sum_i s_i=1}}F(s)<h_*,
 \qquad F_1(r)=F_2(r)=F_3(r)=h.
\end{equation}
We exclude the larger closed condition $h\le h_*$. Sorting the radii
places its parameters in $\mathcal D$ from~\eqref{eq:closed-root},
which also retains zero-radius and antipodal boundaries.

\subsection*{The lower bound used to start the comparison}

By~\eqref{eq:prior-radial-floor}, the completed bound
$\alpha_k\le239/200$ supplies the pointwise estimate
\begin{equation}\label{eq:new-certificate-prior}
 F(s)\ge\frac{200}{239}\sum_i s_i\qquad(s_i\ge0),
\end{equation}
including zero coordinates by continuity. It therefore applies at
every endpoint and every neighboring split. Table~\ref{tab:bound-dependencies}
records the prerequisites; each row uses only earlier rows, although
some tests retain weaker earlier floors.
\begin{table}[ht]
\centering
\caption{The numerical dependency chain. The middle column gives
the principal lower bound for $F(s)/\sum_i s_i$ used in that stage.}
\label{tab:bound-dependencies}
\begin{tabular}{lll}
\toprule
Proved exponent & Earlier radial lower bound & Source\\
\midrule
$753/625=1.2048$ & direct geometry & \cite{Swarm1198}\\
$481/400=1.2025$ & $625/753$ & \cite{Swarm1198}\\
$1201/1000=1.2010$ & $400/481$ & \cite{Swarm1198}\\
$11999/10000=1.1999$ & $1000/1201$ & \cite{Swarm1198}\\
$599/500=1.198$ & $10000/11999$ & \cite{Swarm1198}\\
$11969/10000=1.1969$ & $500/599$ & \cite{Swarm11969}\\
$2393/2000=1.1965$ & $10000/11969$ & \cite{Swarm11965}\\
$2391/2000=1.1955$ & $2000/2393$ & \cite{Swarm1218}\\
$239/200=1.195$ & $2000/2391$ & \cite{Swarm11950}\\
$10161/8503$ & $200/239$ & \cite{Swarm1245}\\
\bottomrule
\end{tabular}
\end{table}

The first row uses Liu's analytic bound $3\sqrt3/4$ for the
regularity premise in Proposition~\ref{prop:radial-minimizer} and direct
geometric exclusions. Thus no row assumes its own conclusion.

\subsection*{From analytic comparisons to a finite cover}

Table~\ref{tab:proof-dependencies} summarizes the logical steps.
The additional comparisons used by inherited tests are proved in
Appendix~\ref{app:auxiliary}.
\begin{table}[ht]
\centering
\caption{The logical role of the analytic statements.}
\label{tab:proof-dependencies}
\begin{tabular}{p{0.45\linewidth}p{0.45\linewidth}}
\toprule
Required fact & Statement supplying it\\
\midrule
A differentiable minimum of the actual radial invariant
& Lemma~\ref{lem:radial-regularity} and
  Proposition~\ref{prop:radial-minimizer}\\
Curvature control when one radius changes
& Lemma~\ref{lem:grounded-curvature}\\
Upper bound after optimizing the other two radii
& Proposition~\ref{prop:profile-cap} and
  Corollary~\ref{cor:profile-four-corners}\\
Lower bound retaining the joint angular data
& Lemma~\ref{lem:gram-polygon} and
  Proposition~\ref{cor:gram-four-planes}\\
Exclusion of every endpoint split and both signs
& Propositions~\ref{prop:split-exclusion} and
  \ref{prop:complete-common-return}\\
Fixed-neighbor, quadratic, midpoint, and retained-origin bounds
& Sections~\ref{sec:radial}--\ref{sec:rotated-comparison}
  and Appendix~\ref{app:auxiliary}\\
\bottomrule
\end{tabular}
\end{table}

A \emph{control} specifies a base, ratio, loss intervals, moving radius,
endpoint and reference tetrahedra. It is accepted only after its
inequalities and hypotheses hold throughout the assigned box. Arc tests
require a nonantipodal base; profiled tests require all three original
angles below $\pi$, regularity and positive denominators; Gram tests
require saturation and positive definiteness. A failed test is inconclusive.
Guards proved on a box remain valid on its subdivisions.

\begin{theorem}[Completed finite exclusion]\label{thm:finite-verification}
Using the pointwise bound~\eqref{eq:new-certificate-prior},
the finite certificate of~\cite{Swarm1245} excludes every positive
stationary minimum satisfying the other conditions of
\eqref{eq:new-stationary-witness} and $h\le8503/10161$.
Its original closed partition has $8\,155$
leaves. All these leaves are completely covered by verified
exclusions, with no unresolved region.
\end{theorem}

\begin{proof}[Verification of the finite implication]
Let $U=2^{30}$. The initial integer box
$[0,\lceil U/3\rceil]\times[0,U/2]^4$, rescaled by $1/U$, contains
$\mathcal D$. The checker reconstructs its entire binary partition:
$5\,950$ leaves have ordinary records and $2\,205$ have signed records.
These are record formats, not different tensor classes. Both closed
children are retained at each bisection. A leaf at depth $d$ has formal
weight $2^{-d}$, and all leaf weights sum exactly to one before clipping
by the ordered radius simplex. Empty radius slices are discarded.

Each terminal proof excludes its entire box or conditional loss interval.
Proposition~\ref{prop:complete-common-return} justifies the two subdivision
rules: children of an original parameter box may choose different complete
comparisons; children of a conditional interval retain its base, ratio and
sign. A complete comparison covers both signs and all loss values in $[0,1]$.

Every numerical enclosure is \emph{directed}: lower bounds round down and
upper bounds round up. Integer inequalities certify square roots, and
finite series with explicit remainders certify angles and logarithms.
Rational interval operations implement Proposition~\ref{prop:split-exclusion}.
Thus an accepted inequality holds on the whole closed assigned region.

The exact union of accepted exclusions covers all original leaves,
with zero remaining weight. The domain audit checks the subdivisions,
interval unions and their membership in the original partition.
This finite closed cover includes boundaries; zero numerical volume
alone would not suffice. Hence no candidate in $\mathcal D$ survives.
\end{proof}

\subsection*{Conclusion over every field}

First let $k$ be algebraically closed. If a spectral point
had $g_\phi(1,1,1)>\beta_*$, Proposition
\ref{prop:radial-minimizer} would produce the witness excluded
by Theorem~\ref{thm:finite-verification}. Hence every spectral
point has $g_\phi(1,1,1)\le\beta_*$. The auxiliary-factor
restriction and Strassen's theorem give
\[
 \AR_k(T)\le n^{10161/8503}
 \qquad\bigl(T\in(k^n)^{\otimes3}\bigr).
\]
For an arbitrary field, pass to its algebraic closure and use
Lemma~\ref{lem:field-transfer}. The cases $T=0$ and $n=1$ follow
directly from the rank definition. Together with the lower bound
from Section~\ref{sec:lower}, this proves Theorem~\ref{thm:main}.

\begin{corollary}[Largest flattening rank]\label{cor:flattening-format}
Let $T$ be a nonzero three-tensor over any field, and let $d$
be the largest of its three flattening ranks. Then
\[
 \AR_k(T)\le d^{10161/8503}.
\]
\end{corollary}

\begin{proof}
The image of the flattening map into each factor is the
smallest subspace of that factor needed to express $T$.
Restrict to these three subspaces, and then pad them to
dimension $d$. Inclusions and projections give restrictions
in both directions, so asymptotic rank is unchanged.
Apply the upper bound in format $d\times d\times d$.
\end{proof}

\subsection*{Reproduction and scope}

The certificate is frozen at revision \texttt{97958f33} in~\cite{Swarm1245}.
Its manifest has $1\,520$ inputs. A fresh execution on 26 November 2026
rebuilt all five native libraries with fatal undefined-behavior checks
and passed all $16$ stages. A separate audit also passed: with search
disabled, it reconstructed coverage and checked $7\,169$ saved repair
trees and $1\,313$ static controls.

The companion contains the pinned sources, prerequisite and execution
records, and mathematical audits. The two executions share the exact
geometric predicates. This is an audited computational proof with the
stated mathematical inputs, rather than a proof-assistant formalization.

\appendix

\section{Limits and radial regularity}\label{app:limits-regularity}

We supply the two technical proofs used in the main reduction.

\subsection{Compatibility in the tangent limit}\label{app:tangent-proof}

\begin{proof}[Proof of Lemma~\ref{lem:tangent-prices}]
For $T\ne0$ with index dimensions $q_i$, joint convexity makes
the quotient in~\eqref{eq:tangent-price-limit} nondecreasing in
$t>0$. Transport bounds it between zero and $\sum_i|v_i|\log_2q_i$,
so the limit exists. Rescaled geodesic distances tend to the cone
distances; transport therefore makes the value independent of the
representing geodesics and continuous on the completion. Replacing
$t$ by $ct$ proves homogeneity.

The represented vectors embed isometrically in a pointed ultralimit
of $(X,t^{-1}d,t^{-1}H,o)$; complete this embedding to obtain $C$.
Its inherited values are precisely~\eqref{eq:tangent-price-limit}.
On every finite support of positive diameter, the diagonal value
is bounded between that diameter and a spanning-tree length. Thus
the normalization in Definition~\ref{def:spectral-space} survives.
The complete geodesic image of $C$ is convex in the CAT(0) limit
space, by uniqueness of geodesics, so the values remain jointly convex.
\end{proof}

\subsection{The radial regularity criterion}\label{app:radial-regularity}

\begin{proof}[Proof of Lemma~\ref{lem:radial-regularity}]
\emph{Duality and a logarithmic lower bound.}
Use the profile \(P=P_r\) at the fixed placement.

At each interior point $P$ has a supergradient, and all its
coordinates are positive since $P$ grows unboundedly in each coordinate.
Consequently~\eqref{eq:radial-energy-definition} gives
\begin{equation}\label{eq:positive-cost-duality}
 P(x)=\inf_{f_i>0}\bigl(Q(f)-D+f\cdot x\bigr).
\end{equation}
This duality does not presume an optimizer at every cost.
Write $F'(r;v)$ for the one-sided directional derivative.
Differentiating~\eqref{eq:radial-energy-identity} gives
\[
 Q'(\boldsymbol1;v)=F'(r;-D_rv).
\]
Homogeneity and the Lipschitz bound dominate the quotient by
a constant times $(1+t)^{-2}$, whose integral is one. Using
$F'(r;v)=\max_{p\in\partial F(r)}p\cdot v$, and similarly for $Q$,
we obtain
\begin{equation}\label{eq:radial-subgradient-duality}
 \partial Q(\boldsymbol1)=-D_r\,\partial F(r).
\end{equation}

Set $g_i=r_ip_i>0$. Since $\sum_i g_i=D$, duality gives
$P(g)=Q(\boldsymbol1)$ and makes $g$ a maximizer of
$P(x)-\sum_i x_i$. Thus $\boldsymbol1$ is a supergradient at $g$.
Insert $F(z)\ge p\cdot z$ into the energy identity to get
\[
 Q(f)-Q(\boldsymbol1)\ge-\sum_i g_i\ln f_i.
\]
Minimizing in~\eqref{eq:positive-cost-duality} yields
\begin{equation}\label{eq:profile-log-support}
 P(x)\ge P(g)+\sum_i g_i\ln(x_i/g_i).
\end{equation}

\emph{A strict quadratic remainder.}
Define the nonnegative convex remainder
\[
 R(v)=P(g)+\sum_i v_i-P(g+v),\qquad g+v>0,
\]
and put \(v_i=\sqrt{g_i}\,w_i\), \(\psi(w)=2R(v)\).
Taylor expansion of \eqref{eq:profile-log-support} gives
\(\psi(w)\le |w|^2+O(|w|^3)\).
Let $\mathbf e_i$ denote the $i$th standard coordinate vector
in the width space $\mathbb R^3$. The one-coordinate concavity
of \(\exp(P/r_i)\), with the supporting slope supplied by
\(\boldsymbol1\), gives
\[
 P(g+\sqrt{g_i}\,t\mathbf e_i)-P(g)
       \le r_i\ln(1+\sqrt{g_i}\,t/r_i).
\]
For both signs of small \(t\), consequently,
\[
 \psi(t\mathbf e_i)\ge p_i t^2-O(|t|^3).
\]

To combine these bounds, choose $0<\theta<1$ so that
\(S=\sum_i[1-(1-\theta)p_i]<1\), and put
\(s_i=1-(1-\theta)p_i\ge\theta\).
Given \(w\), choose \(i\) maximizing \(w_i^2/s_i\), set
\(t=\theta w_i/s_i\), and
\(w'=(t\mathbf e_i-\theta w)/(1-\theta)\).
Convexity at \(t\mathbf e_i=\theta w+(1-\theta)w'\) gives
\[
 \psi(w)\ge
 \frac{\theta}{1-\theta}
       \left(\frac{w_i^2}{s_i}-|w|^2\right)-O(|w|^3)
 \ge
 \frac{\theta}{1-\theta}(S^{-1}-1)|w|^2-O(|w|^3).
\]
Thus \(R(v)\ge c|v|^2\) near zero for some \(c>0\).

Another subgradient $p'$ would give positive subgradients
$p_\varepsilon=(1-\varepsilon)p+\varepsilon p'$ and distinct
dual maximizers $D_rp_\varepsilon\to g$, where $R$ vanishes.
This contradicts the strict quadratic bound. The subgradient is
unique. Compactness in $[0,1]^3$ and upper semicontinuity keep
all nearby subgradients positive with sum greater than two.
The same argument gives differentiability there; convexity makes
the gradient continuous.

\emph{Local Lipschitz continuity of the gradient.}
The quadratic constants are uniform on a smaller neighborhood.
Convexity extends
\(R(v)\ge c|v|^2\), valid for \(|v|\le\varepsilon\), to
\(R(v)\ge c\varepsilon|v|\) outside that ball.
For small \(b\), duality therefore gives
\begin{equation}\label{eq:energy-quadratic-remainder}
 Q(\boldsymbol1+b)-Q(\boldsymbol1)+g\cdot b
 =\sup_{g+v>0}\{-b\cdot v-R(v)\}
 \le \frac{|b|^2}{4c}.
\end{equation}
Write
\[
 B_F(z)=F(r+z)-F(r)-p\cdot z\ge0,\qquad
 z_t=D_r\left[
       \left(\boldsymbol1+\frac{b}{1+t}\right)^{-1}
                   -\boldsymbol1\right],
\]
where inversion is coordinatewise.
Equation~\eqref{eq:radial-energy-identity} gives exactly
\[
 Q(\boldsymbol1+b)-Q(\boldsymbol1)+g\cdot b
 =\int_0^\infty\frac{B_F(z_t)}{1+t}\,dt
       +\sum_i g_i\bigl(b_i-\ln(1+b_i)\bigr).
\]
The last sum is nonnegative. Set \(b_i=-2z_i/r_i\).
For \(0\le t\le1\),
\(z_t=2z/(1+t)+O(|z|^2)\).
The continuous gradient makes the error in the corresponding
remainder \(o(|z|^2)\), uniformly in this interval.
Convexity gives \(B_F(\lambda z)\ge\lambda B_F(z)\) for
\(\lambda\ge1\), and
\(\int_0^1 2(1+t)^{-2}dt=1\). Thus
\eqref{eq:energy-quadratic-remainder} bounds \(B_F(z)\) by a
locally uniform constant times \(|z|^2\).
For a sufficiently large $C$, the function $F(r)-C|r|^2$
therefore has an affine upper support at every point of a smaller
convex neighborhood, and is concave there. This semiconcavity,
together with convexity of $F$, gives the asserted $C^{1,1}$ regularity.

\emph{The inverse-matrix inequality.}
At almost every point \(F\) has a second-order Taylor expansion.
Expanding \eqref{eq:radial-energy-identity} at unit costs gives
the Hessian \(Q''(\boldsymbol1)=A\) in
\eqref{eq:radial-inverse-matrix}; the factor \(1/2\) comes from
\(\int_0^\infty(1+t)^{-3}dt=1/2\).
The matrix is positive definite because \(g_i>0\) and
\(\nabla^2F\) is positive semidefinite. Dual minimization in
\eqref{eq:positive-cost-duality} gives
\[
 P(g+v)=P(g)+\sum_i v_i-\tfrac12v^{\mathsf T}A^{-1}v+o(|v|^2).
\]
Indeed the positive quadratic form localizes the minimizing
cost perturbation to size \(O(|v|)\), after which ordinary
quadratic minimization applies. Comparison with the preceding
one-coordinate logarithmic upper bound proves
\eqref{eq:radial-inverse-diagonal}.
\end{proof}

\section{Regularity of the optimized profile}
\label{app:profile-regularity}

We complete Lemma~\ref{lem:profile-regularity}, using its definition
of a smooth lower test.

\begin{lemma}[Transfer to a smooth lower test]
\label{lem:inverse-lower-test}
Suppose $F$ is $C^{1,1}$ near a positive triple $r$ and satisfies
the inverse inequality~\eqref{eq:radial-inverse-diagonal}
almost everywhere there. If a smooth function $\psi$ touches
$F$ from below at $r$ and
\[
 A_\psi=\operatorname{diag}(r_iF_i(r))
       +\tfrac12D_r\nabla^2\psi(r)D_r
\]
is positive definite, then
$\bigl(A_\psi^{-1}\bigr)_{ii}\ge1/r_i$ for each $i$.
\end{lemma}

\begin{proof}
Choose a closed ball about $r$ on which $F-\psi\ge0$.
For $\varepsilon>0$ and sufficiently small vectors $v$,
minimize on this ball the function
\[
 F(x)-\psi(x)+\varepsilon|x-r|^2-v\cdot(x-r).
\]
Its minima lie in the interior. Let $N$ be the null set
where the second-order expansion of $F$ or its inverse
inequality is unavailable. The gradient of
$F-\psi+\varepsilon|x-r|^2$ is Lipschitz, so its image of
$N$ is a null set. Choose $v_n\to0$ outside that image,
and let $x_n$ be a corresponding minimizer. Then $x_n\notin N$.
Moreover $\varepsilon|x_n-r|^2\le |v_n||x_n-r|$,
so $x_n\to r$. At these minima,
\[
 \nabla^2F(x_n)\succeq\nabla^2\psi(x_n)-2\varepsilon I.
\]
Here $B\succeq C$ means that $B-C$ is positive semidefinite.
Form the weighted matrices using the same radii $x_n$ and
the actual gradient of $F$ at $x_n$. For sufficiently small
$\varepsilon$ and sufficiently large $n$, the matrix formed
from the right side is positive definite and is at most
the actual matrix $A_F(x_n)$. Inverting positive definite
matrices reverses this order. Its inverse diagonal is
therefore at least $1/(x_n)_i$. First let $n\to\infty$,
then let $\varepsilon\downarrow0$. Continuity of inversion
proves the claim.
\end{proof}

The rank-one calculation in~\eqref{eq:profile-Schur} now applies
even if all attaining splits lie in a set of three-dimensional
measure zero.

At a boundary split the upper contact is
\[
 f_k(t,z)=\frac{t+z+D}{2},\qquad
 D=\sqrt{t^2+z^2+2ktz},\qquad \tfrac12\le k<1.
\]
Its derivatives are
\[
 (f_k)_t=\frac{1+(t+kz)/D}{2},\qquad
 (f_k)_{tt}=\frac{(1-k^2)z^2}{2D^3}.
\]
Since $D\ge t+kz$ and $D\ge t$,
\[
 \frac{t(f_k)_{tt}}{2(1-(f_k)_t)}
 =\frac{t(D+t+kz)}{2D^2}\le1.
\]
A smooth lower test for $g$ is also a lower test for $f_k$
at this contact. Its first derivative equals $(f_k)_t=g_t$
and its second derivative is at most $(f_k)_{tt}$.
This proves the lower-test version of
\eqref{eq:profile-curvature} at a boundary split as well.

On a compact positive interval, $0\le g_t\le1$ and $g-t>z/2$
bound the right side of~\eqref{eq:profile-curvature} by a constant
$C$. Thus every lower test for $g(t,z)-Ct^2/2$ has nonpositive
second derivative. This function is concave: otherwise a shallow
strictly convex quadratic through two chord endpoints lies above
it somewhere inside. Translating that quadratic down to its first
lower contact gives an interior contact of positive curvature,
a contradiction. Convexity of $g$ and this semiconcavity make $g_t$
locally Lipschitz. At a second-order point, subtracting a small
positive quadratic from the Taylor polynomial and then letting its
coefficient tend to zero proves~\eqref{eq:profile-curvature}.

\section{Supplementary comparisons}
\label{sec:auxiliary-comparisons}\label{app:auxiliary}
This appendix supplies the short-arc and scalar estimates used alongside
the comparisons of Sections~\ref{sec:profiled} and~\ref{sec:gram-comparisons}.
Fix a trial exponent $\beta>1$ and a positive minimizing radius vector
$r$ of sum one with $F(r)\le h_*:=1/\beta$. Write
$p_{ij}=d_{ij}(r)$ as in~\eqref{eq:tangent-sides}.

\subsection{Midpoints and short arcs}
Choose an ordered base $i,j$ with $\theta=\theta_{ij}<\pi$,
and let $k$ be the remaining index. Put
\begin{equation}\label{eq:base-parameters}
 \begin{gathered}
 q=\cos(\theta/2)=\sqrt{\frac14-\frac12w_{ij}},\qquad
 s=\sin(\theta/2)=\sqrt{\frac34+\frac12w_{ij}},\\
 A_i=w_{ij}+w_{ik},\qquad A_j=w_{ij}+w_{jk}.
 \end{gathered}
\end{equation}
Rotate the models of Lemma~\ref{lem:regular-link-model} to fix the base:
\begin{equation}\label{eq:fixed-base-model}
 0,\quad r_i(q,-s,0),\quad r_j(q,s,0),\quad
 r_k(\xi,Y,\sqrt{1-\xi^2-Y^2}).
\end{equation}
Denote their mean width by $\Psi^{ij}(\xi,Y)$. Every supplied model
has a real square root and satisfies
\begin{equation}\label{eq:model-width-budget}
 \Psi^{ij}(\xi,Y)\le h_*.
\end{equation}
The two moving sides contract precisely when their dot products increase:
\begin{equation}\label{eq:nonexpanding-dots}
 q\xi-sY\ge-\frac12-w_{ik},\qquad
 q\xi+sY\ge-\frac12-w_{jk}.
\end{equation}
In particular, raising a nonpositive $\xi$ towards zero, with $Y$
fixed and unit norm restored, contracts these sides. Gaussian comparison
then decreases the width. We use this replacement below.

Let $\gamma(t)$ be the unit-speed direction-space arc from $e_i$ to
$e_j$, and put $t_0=\theta/2$ and
$f(t)=\cos d_\Sigma(\gamma(t),e_k)$. Stationarity gives
\begin{equation}\label{eq:arc-stationarity}
 f(t)\le-2q\cos(t-t_0).
\end{equation}
The \emph{midpoint slack} is $\sigma=-2q-f(t_0)\ge0$.
At regular parameters, rotation through $\eta=t-t_0$ gives
\begin{equation}\label{eq:rotated-coordinates}
 \xi=f(t)\cos\eta-f'(t)\sin\eta,\qquad
 Y=f(t)\sin\eta+f'(t)\cos\eta.
\end{equation}
A convergent sequence of such models approaching $t_0$ gives a
midpoint model with $\xi=-2q-\sigma$ and width at most $h_*$.
Its dot-product constraints become
\begin{equation}\label{eq:actual-midpoint-range}
 -A_j+q\sigma\le sY\le A_i-q\sigma.
\end{equation}

\begin{lemma}[An upper bound for the slack]\label{lem:slack-test}
If $\sigma\ge\tau\ge0$, there is a real $Y$ with
\begin{equation}\label{eq:midpoint-test}
 \frac{-A_j+q\tau}{s}\le Y\le\frac{A_i-q\tau}{s},\qquad
 (-2q-\tau)^2+Y^2\le1,\qquad
 \Psi^{ij}(-2q-\tau,Y)\le h_*.
\end{equation}
Excluding this set proves $\sigma<\tau$; at $\tau=0$ it
excludes the configuration.
\end{lemma}
\begin{proof}
Raise the midpoint coordinate from $-2q-\sigma$ to $-2q-\tau$.
This preserves a real unit direction and decreases the width;
\eqref{eq:actual-midpoint-range} gives the asserted interval.
\end{proof}

\begin{lemma}[Selection on a short arc]\label{lem:arc-selection}
For $0<\ell<\tan t_0$, some regular parameter with
$0\le\tan(t-t_0)\le\ell$ satisfies
\begin{equation}\label{eq:coupled-window}
 Y\le\frac{\sigma}{\ell},\qquad
 \xi\le-2q+\ell(-Y)_+,\qquad (-Y)_+=\max\{-Y,0\}.
\end{equation}
\end{lemma}
\begin{proof}
Set $u=\tan(t-t_0)$ and $g(u)=f(t_0+\arctan u)/\cos(t-t_0)$.
Then $g'=Y$ almost everywhere, $\xi=g-uY$, $g\le-2q$, and
$g(0)=-2q-\sigma$. Absolute continuity on $[0,\ell]$ forces
$Y\le\sigma/\ell$ at some regular point: otherwise integration
would give $g(\ell)>-2q$. The identity for $\xi$ proves the
second inequality.
\end{proof}

\begin{lemma}[The two signs of the transverse coordinate]
\label{lem:signed-alternatives}
Suppose $\sigma\le\bar\sigma$ and
\[
 0<\ell<\tan t_0,\qquad s-q\ell>0,\qquad
 \frac{\ell A_j}{s-q\ell}\le2q.
\]
At least one of the following sets is nonempty:
\begin{align}
 &0\le Y\le\min\left(\frac{A_i}{s},\frac{\bar\sigma}{\ell}\right),
 \quad 4q^2+Y^2\le1,\quad \Psi^{ij}(-2q,Y)\le h_*;
 \label{eq:positive-window}\\
 &-\frac{A_j}{s-q\ell}\le Y\le0,\quad
 (-2q-\ell Y)^2+Y^2\le1,\quad
 \Psi^{ij}(-2q-\ell Y,Y)\le h_*.
 \label{eq:negative-window}
\end{align}
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:arc-selection}. If $Y\ge0$, its inequalities
and~\eqref{eq:nonexpanding-dots} give the first interval;
raise $\xi$ to $-2q$.
If $Y=-v\le0$, the same inequalities give
$(s-q\ell)v\le A_j$. The hypotheses allow us to raise $\xi$ to
$-2q+\ell v\le0$. Both replacements decrease the width.
\end{proof}
Thus both signs must be excluded for one admissible $\ell$.
Reversing the base examines the other side of the midpoint.

\subsection{Width and perimeter bounds}
In these tests $\xi=b+cY$ is affine in $Y$, and
$z=\sqrt{1-(b+cY)^2-Y^2}$. The dihedral formula
\eqref{eq:dihedral-width} and the linear supports
\eqref{eq:cartesian-support} bound the width from below.
If the coefficient of $r_kz$ in a chosen support is nonnegative,
that support is concave in $Y$ on each valid interval, so the
smaller endpoint value is a lower bound. The outer parameters
are still bounded uniformly on their box.

A bound that also covers degenerate models is
\begin{equation}\label{eq:width-errors}
 W(0,P_1,P_2,P_3)\ge W(0,Q_1,Q_2,Q_3)-\sum_{a=1}^3e_a,
 \qquad \|P_a-Q_a\|\le e_a.
\end{equation}
Indeed, the second hull lies in the first plus the segments
$[0,Q_a-P_a]$. This addition takes all sums of one point from each set.
Mean width is monotone under inclusion and additive under set
addition, and a segment has width equal to its length.

For perimeter bounds, write $P=p_{ij}+p_{ik}+p_{jk}$.
At the actual midpoint the dot-product increases are
\[
 \ell_i=A_i-q\sigma-sY,\qquad \ell_j=A_j-q\sigma+sY,\qquad
 \ell_i+\ell_j=B-2q\sigma\ge0,\quad B=A_i+A_j.
\]
The moving lengths $L_{uk}$ satisfy
\[
 L_{uk}^2=p_{uk}^2-2r_ur_k\ell_u,\qquad
 \frac{p_{uk}-L_{uk}}2=\frac{r_ur_k\ell_u}{p_{uk}+L_{uk}}
 \quad(u=i,j).
\]
If $c_{\mathrm{loss}}$ bounds both coefficients and $G$ is a uniform
lower bound for the retained-origin gain, then
\begin{equation}\label{eq:proved-midpoint-loss}
 h_*\ge\frac P2-c_{\mathrm{loss}}(B-2q\sigma)+G.
\end{equation}
Only positive denominators are used; the first coordinate gives
$L_{uk}\ge q(r_u+2r_k)$ at an actual or saturated midpoint.

Alternatively, on $\ell_i,\ell_j\ge0$, $\ell_i+\ell_j\le L$,
the sum
\[
 \sqrt{p_{ik}^2-2r_ir_k\ell_i}
 +\sqrt{p_{jk}^2-2r_jr_k\ell_j}
\]
is concave and decreasing in each loss. If both full-loss
radicands are nonnegative, its minimum occurs at $(L,0)$ or
$(0,L)$. Such auxiliary endpoints need not be realized:
the gain added to their perimeter bound must hold throughout
the actual model family. The same endpoint rule applies when
upper dot products are affine in $Y$ and the radicands remain
nonnegative. An endpoint upper dot product below $-1$ may be
raised to $-1$, which only lowers the resulting bound.

For an upper dot product $\alpha\ge-1$, put
$\zeta=|r_u-r_v|/(r_u+r_v)$. The side ratio satisfies
\[
 \left(\frac{L_{uv}}{r_u+r_v}\right)^2
 =\frac{2-2\alpha+(2+2\alpha)\zeta^2}{4}.
\]
Equivalently $\alpha=-1/2-a$, where $a=w_{uv}-\ell$ is the
effective angular weight. The ratio decreases with $\alpha$
and increases with $\zeta^2$. After checking nonnegative
radicands and positive denominators, these monotonicities
give uniform side-ratio bounds. The resulting linear form
in the radii is minimized by allocating the available mass
to its smallest coefficients, subject to the radius intervals.

At a saturated midpoint, write $w=w_{ij}$. On the half
$0\le Y\le(w+w_{ik})/s$, both moving weights start at $-w$;
at the far endpoint $ik$ has its original weight and $jk$
has weight $-(2w+w_{ik})$. The negative half exchanges $i,j$.
On either half,
\[
 z^2\ge\left[2w-\frac{(w+w_f)^2}{3/4+w/2}\right]_+,
 \qquad [a]_+=\max\{a,0\},
\]
where $w_f$ is the original weight of the unchanged endpoint edge.
The bracket increases with $w$ and decreases with $w_f$ on
$[0,1/2]^2$. Each half uses its own perimeter and gain bounds, and both must be excluded.

A slack refinement assumes $\sigma\ge\tau$ and uses
$L=B-2q\tau$ as a total-loss upper bound, with outward rounding.
Negative $L$ is impossible. Otherwise the endpoint test applies,
using the gain justified by the previous upper bound on $\sigma$.
A contradiction proves $\sigma<\tau$.

\subsection{Plane-distance bounds}\label{app:active-heron-height}
For the vertices in~\eqref{eq:fixed-base-model}, let $K$ be their
nondegenerate triangle, $P_K$ its perimeter, and $d$ its plane
distance from the origin. Write $\widehat p_{ij}=\|x_i-x_j\|$.
The base-line distance and its unit normal towards the line are
\[
 b=\frac{2r_ir_jqs}{\widehat p_{ij}},\qquad
 \nu=\frac{(s(r_i+r_j),q(r_i-r_j))}{\widehat p_{ij}}.
\]
For $|\xi|\le f_+$, $|Y|\le y_+$, put $J=f_++y_+|\nu_y|$.
The determinant of the tips is $\widehat p_{ij}br_kz$, while
their double area is
$\widehat p_{ij}\sqrt{(b-r_k(\xi\nu_x+Y\nu_y))^2+(r_kz)^2}$.
Taking their quotient gives
\begin{equation}\label{eq:scalar-line-distance}
 d\ge D(b,r_k,z,J):=
 \frac{br_kz}{\sqrt{(b+r_kJ)^2+(r_kz)^2}}.
\end{equation}
This increases with $b,r_k,z$ and decreases with $J$, since
\[
 D^{-2}=b^{-2}+\frac{(r_k^{-1}+J/b)^2}{z^2}.
\]
A vanishing lower input gives the bound zero.

The same calculation applies without the normalization $\sum r_i=1$.
If $P_K\le2S$ and
$\mathcal D=|\det(x_i,x_j,x_k)|=2r_ir_jr_kqsz$, then
\[
 2\operatorname{area}(K)\le\frac{P_K^2}{6\sqrt3}
 \le\frac{2S^2}{3\sqrt3},\qquad
 d\ge\frac{3\sqrt3\,\mathcal D}{2S^2}.
\]
The area inequality follows from Heron's formula:
with side lengths $a,b,c$ and $t=P_K/2$, the three factors
$t-a,t-b,t-c$ sum to $t$,
so their product is at most $(t/3)^3$.
One may take $S=\sum r_i$ at any endpoint, or $S=h_*$
for the normalized models satisfying~\eqref{eq:model-width-budget}.

At an actual midpoint, \eqref{eq:actual-midpoint-range} and
$\sigma\le\bar\sigma$ imply
\[
 z^2\ge\left[1-(2q+\bar\sigma)^2
             -\left(\frac{\max\{A_i,A_j\}}s\right)^2\right]_+.
\]
For a saturated midpoint or signed-window replacement with
$|\xi|\le2q$, use instead $z^2\ge[2w_{ij}-y_+^2]_+$.

A sharper area estimate retains one short side. If $A_1,A_2,C$
are the squared sides, $\overline S\ge A_1+A_2$,
$\overline C\ge C$, and $C_*=\min(\overline C,\overline S)$,
Heron's identity gives
\[
 16\operatorname{area}(K)^2
 =2C(A_1+A_2)-(A_1-A_2)^2-C^2
 \le2C_*\overline S-C_*^2.
\]
Here $C_*$ maximizes $2x\overline S-x^2$ on $[0,\overline C]$.
A positive determinant lower bound $D_-$ therefore gives
\begin{equation}\label{eq:active-heron-distance}
 d\ge\frac{2D_-}{\sqrt{2C_*\overline S-C_*^2}}.
\end{equation}
If no positive determinant bound is available, use zero.

For the saturated model of Lemma~\ref{lem:rotated-coefficients},
put $\zeta=z(w+v)$ and denote its third unit vector by $(f,y,Z)$.
The formulas in~\eqref{eq:normalized-angular-loss}
and~\eqref{eq:raised-first-coordinate} yield
\[
 Z^2=2w+2(\lambda-1)\zeta
   -\zeta^2\left(\frac{(\lambda-1)^2}{4q^2}
                  +\frac{(\lambda+1)^2}{4s^2}\right).
\]
This identity and $Z^2=1-f^2-y^2$ give two lower bounds;
their maximum can be used in $\mathcal D=2r_ar_br_iqsZ$.

On a redistribution rectangle the radii are
$(a+T,(1-a)\rho,(1-a)(1-\rho))$, with fixed $T$,
$0\le a,\rho\le1$, and $a+T\ge0$ throughout.
Their product is minimized at a corner: $\rho(1-\rho)$ is
concave, and $(a+T)(1-a)^2$ has derivative
$(1-a)(1-3a-2T)$ and no interior minimum.
After checking $|c_{\ell m}|\le1$ at every angular corner,
each squared side
$r_\ell^2+r_m^2+2c_{\ell m}r_\ell r_m$ is a nonnegative
quadratic form, separately convex in $a,\rho$ and affine
separately in $w,v,z$. Its upper bound, and that of $A_1+A_2$,
therefore occur at consistent radius and angular corners.
For the sum $A_1+A_2$, both sides are evaluated at one corner
before taking the maximum.
These observations justify the determinant and area inputs
to~\eqref{eq:active-heron-distance}.


\subsection{Variance and rational bounds for the retained-origin gain}
\label{app:active-scalar-estimates}
Let $x_1,x_2,x_3$ form a nondegenerate comparison triangle, and
write $W=W(\{0,x_1,x_2,x_3\})$, so that $F(r)\ge W$. In this subsection $P$ denotes
its \emph{half-perimeter}, $d>0$ its plane distance, and
$R_0\ge\max_i\|x_i\|$. Let $h$ be its planar support function
relative to the projected origin, $\mathbb E$ the circle average,
and $\mu=\mathbb E h=P/\pi$.
Equation~\eqref{eq:origin-support-integral} gives
$W=P+\mathbb E J_d(h)$.
We refine this lower bound using the variance of $h$ and a rational
estimate of $J_d$, as required by the certificate~\cite{Swarm1245}.

\begin{lemma}[Triangle support variance]\label{lem:active-support-variance}
For any nondegenerate planar triangle and any planar origin,
$\mathbb E(h-\mu)^2\ge\mu^2/32$.
\end{lemma}
\begin{proof}
The directions supported at vertex $i$ form an interval of length
$2u_i$, where $0<u_i<\pi/2$ and $\sum_i u_i=\pi$.
Centering the angular coordinate on that interval gives
$h=A_i\cos\theta+B_i\sin\theta$. Put
$c(u)=u+\sin u\cos u$ and $Q(u)=4\sin^2u/c(u)$.
Integration and Cauchy--Schwarz give, for either sign of $A_i$,
\[
 2\pi\mu=\sum_i2A_i\sin u_i,\qquad
 \int_0^{2\pi}h^2\ge\sum_i A_i^2c(u_i)
 \ge\frac{(2\pi\mu)^2}{\sum_iQ(u_i)}.
\]
The function $Q$ is concave: the derivative
\[
 (2u-Q(u))'=2\left(\frac{u-\sin u\cos u}{u+\sin u\cos u}\right)^2
\]
is nondecreasing because $\sin(2u)/(2u)$ decreases on $[0,\pi/2]$.
Thus $\sum_iQ(u_i)\le3Q(\pi/3)=9/(\pi/3+\sqrt3/4)$, whence
\[
 \mathbb E(h-\mu)^2
 \ge\left(\frac{2\pi^2}{27}+\frac{\pi\sqrt3}{18}-1\right)\mu^2
 >\frac{\mu^2}{32}.
\]
The last inequality follows already from
$\pi>157/50$ and $\sqrt3>433/250$.
\end{proof}

\begin{lemma}[A rational retained-origin bound]
\label{lem:active-rational-gain}
For $0<p\le P$, $0<\delta\le d$, set
\[
 A=(50p/157)^2,\quad B=\delta^2,\quad
 D_0=R_0^2-\frac23\left(\frac4{27}-(50/157)^2\right)p^2.
\]
Then $D_0>0$ and
\begin{align}
 W&\ge p+\mathcal B(p,\delta)
       +\frac{\delta^3(7p/22)^2}{32D_0^2},
       \label{eq:active-rational-gain}\\
 \mathcal B(p,\delta)&=
 \frac{\delta^3(5005A^2+5082AB+969B^2)}
 {35(429A^3+693A^2B+315AB^2+35B^3)}.
       \label{eq:active-degree-two-gain}
\end{align}
Replacing $D_0^2$ by $R_0^4$ gives a weaker valid correction.
When $p=0$ or $\delta=0$, both corrections may be set to zero;
for degenerate triangles use the half-perimeter alone.
\end{lemma}
\begin{proof}
Write $\eta=h-\mu$ and $V=\mathbb E\eta^2$. Taylor's formula
and~\eqref{eq:origin-gain-derivatives} give
\[
 \mathbb E J_d(h)-J_d(\mu)
 =2d^3\mathbb E\left[\eta^2\int_0^1
 \frac{1-t}{((\mu+t\eta)^2+d^2)^2}\,dt\right].
\]
The measure $2(1-t)\eta^2\,dt\,d\theta/(2\pi V)$ has mass one.
The projected vertices $y_i$ have norm at most
$\rho=\sqrt{R_0^2-d^2}$. For their side lengths $a,b,c$,
\[
 4P^2\le3(a^2+b^2+c^2)
 =9\sum_i\|y_i\|^2-3\left\|\sum_i y_i\right\|^2
 \le27\rho^2.
\]
Consequently, with $\kappa=4/27-1/\pi^2>0$,
$\mu^2+d^2\le R_0^2-\kappa P^2$ and $h^2+d^2\le R_0^2$.
Convexity of the square bounds the Taylor denominator before
squaring by $R_0^2-(1-t)\kappa P^2$.
The above measure gives $1-t$ mean $2/3$; Jensen's inequality
for $s\mapsto s^{-2}$ yields
\[
 \mathbb E J_d(h)-J_d(\mu)
 \ge\frac{d^3V}{[R_0^2-\frac23\kappa P^2]^2}.
\]
The bracket lies between $R_0^2/3$ and $D_0$, so in particular
$D_0>0$. The variance lemma and
$P\ge p$, $d\ge\delta$, $157/50<\pi<22/7$ now give the last
term of~\eqref{eq:active-rational-gain}.

For the other term, $P+J_d(P/\pi)$ increases with $P,d$:
\eqref{eq:origin-gain-derivatives} gives monotonicity in $d$,
and, for $s>0$,
\[
 J_d'(s)=-\arctan(d/s)+\frac{ds}{d^2+s^2}\ge-\frac\pi2.
\]
Its $P$-derivative is therefore at least $1/2$.
This permits simultaneous replacement of $P,d$ by their lower
bounds $p,\delta$. We now bound $J_\delta(p/\pi)$.
The positive-support integral of Lemma~\ref{lem:basic-apex-gain} gives
\[
 J_\delta(p/\pi)
 =\delta^3\int_0^1\frac{t^2}{(p/\pi)^2+\delta^2t^2}\,dt
 \ge\delta^3\int_0^1\frac{t^2}{A+Bt^2}\,dt.
\]
The identity
\[
 \frac1{A+Bt^2}-2q(t)+(A+Bt^2)q(t)^2
 =\frac{[1-(A+Bt^2)q(t)]^2}{A+Bt^2}\ge0
\]
gives a rational lower bound by choosing
$q(t)=c_0+c_1t^2+c_2t^4$. With
\[
 v_i=\frac1{2i+3},\qquad
 K_{ij}=\frac A{2i+2j+3}+\frac B{2i+2j+5}\quad(0\le i,j\le2),
\]
integration against $t^2$ gives $2v^{\mathsf T}c-c^{\mathsf T}Kc$.
The matrix $K$ is positive definite, since its quadratic form is
$\int_0^1t^2(A+Bt^2)q(t)^2\,dt$.
Maximization gives $v^{\mathsf T}K^{-1}v$; solving this
three-dimensional system gives exactly $\mathcal B(p,\delta)/\delta^3$.
\end{proof}

The isolated gain $\mathcal B(p,\delta)$ decreases with $p$ and
increases with $\delta$. Indeed, writing $K=AK_0+\delta^2K_1$,
both $K_0,K_1$ are positive definite by the same integral argument.
Increasing $A$ decreases $K^{-1}$ in the positive-semidefinite order,
whereas
\[
 \delta^3K^{-1}
 =\delta\,[K_1+(A/\delta^2)K_0]^{-1}
\]
increases with $\delta$.
Thus if $P\le p^+$ and $P-Q(r)\ge c$, then
\[
 W-Q(r)\ge c+\mathcal B(p^+,\delta)
                   +\frac{\delta^3(7p/22)^2}{32D_0^2}.
\]
The isolated gain uses the \emph{upper} half-perimeter bound
$p^+$; the variance correction uses the lower bound $p$.
One available upper bound is $P\le\sum_i\|x_i\|$.

\end{document}